\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=25mm,bottom=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,enumitem,microtype}
\usepackage{pict2e,xcolor,hyperref}
\definecolor{ink}{HTML}{183B52}
\definecolor{teal}{HTML}{006D69}
\hypersetup{colorlinks=true,urlcolor=teal,linkcolor=ink,citecolor=teal,
 pdftitle={Additive Running Times for Multiple-Choice Integer Programming with a Fixed Number of Constraints},pdfauthor={Klaus Jansen, Lis Pirotton}}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}\newtheorem{example}[theorem]{Example}
\newcommand{\Ot}{\widetilde O}
\newcommand{\eps}{\varepsilon}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}

\newcommand{\floor}[1]{\lfloor#1\rfloor}
\newcommand{\ceil}[1]{\lceil#1\rceil}
\newcommand{\smallhead}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\setlist{itemsep=3pt,topsep=5pt,parsep=0pt}
\allowdisplaybreaks
\newcommand{\CM}{\textup{CMZ}}
\newcommand{\Vol}{\mathcal V}

\newcommand{\cD}{\mathcal D}
\newcommand{\cB}{\mathcal B}

\newcommand{\dist}{\operatorname{dist}}

\newcommand{\conv}{\operatorname{conv}}

\title{\Large\bfseries Additive Running Times for Multiple-Choice Integer\\
Programming with a Fixed Number of Constraints}
\author{Klaus Jansen \qquad Lis Pirotton}
\date{Research draft \quad 31 December 2026}
\begin{document}
\maketitle
\thispagestyle{plain}
\begin{abstract}
We study exact profit maximization with one menu per class and $d$
coupling constraints. A binary integer specifies how many times a
class must choose, with repetition. Let $L$ be the input length and
$V$ the product of the within-class weight ranges, each raised to at
least one. For fixed $d$ and logarithmic profit differences we give a
deterministic reduction to the projected cover lemma of Chen,
Mao and Zhang and the product LP routine of Chen, Huang, Mao
and Zhang. With these inputs the bit bound is
$\Ot_{d,\eps}(L+V^2 W^\eps)$ for arbitrary menus.
The construction balances the differences of many candidate assignments
simultaneously. It protects a small set of labels before rounding and
charges changes between consecutive assignments to a traversal of the
prediction tree. We prove the lattice estimates for general
menu switches and the width test for the rational slice used
in the reduction.
\end{abstract}
\begingroup\small\setlength{\parskip}{0pt}
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0pt}{2em}}
\makeatother

\section{Introduction}

A class $i$ has a nonempty finite menu $S_i$. An option $a$ has
an integer column $w_i(a)\in\Z^d$ and an integer profit $\pi_i(a)$.
Select one option from each menu so that the sum of the columns
is at most a given capacity vector, component by component.
Maximize the sum of the profits. We also allow prescribed equality
rows. Optional classes can contain a zero option. If a binary
multiplicity is specified, the class represents that many independent
copies and the output gives counts. In the proof each individual
copy in the reduced instance is called a \emph{label}.

More formally, let $u_i$ denote the prescribed number of choices,
and let $C_j$ be the capacity in row $j$. For upper bounds the problem is
\[
 \begin{aligned}
 \max\quad &\sum_i\sum_{a\in S_i}\pi_i(a)x_{ia}\\
 \text{subject to}\quad &\sum_{a\in S_i} x_{ia}=u_i &&(\text{each }i),\\
 &\sum_i\sum_{a\in S_i} w_{ij}(a)x_{ia}\le C_j &&(1\le j\le d),\\
 &x_{ia}\in\Z_{\ge0} &&(\text{each }i,a).
 \end{aligned}
\]
Only the last $d$ aggregate constraints couple distinct classes.
Replacing integrality by nonnegativity over the reals gives the
\emph{product LP}. Its optimum gives an upper bound on the integer
profit. When we minimize negated profit the direction reverses.
We can discard a class of multiplicity zero.

Let $W_j$ be the maximum, over the menus, of the difference
between the largest and smallest entries in row $j$, raised to
at least one. Set
\[
 V=\prod_{j=1}^d W_j,\qquad W=\max_j W_j,\qquad
 b=1+\ceil{\log_2(1+P)},
\]
where $P$ is the maximum within-menu profit range.
We count bit operations with random access. The input length
in bits is $L$, and a tilde hides powers of $\log(2+L+W)$.
Profits are \emph{short} if $b=O(\log(2+L+W))$ with a fixed
constant. A large common profit offset in a menu is harmless.

\begin{theorem}[Additive bound for short profits]\label{th:goal}
Fix $d$ and $\eps>0$. Assume the projected cover of
\cite[Lemma 6.1]{cm} in the form stated in
Section~\ref{sec:prune} and the product LP algorithm
of~\cite[Appendix A]{ch}. There is a deterministic algorithm
for arbitrary menus and short profits with bit cost
\[
  \Ot_{d,\eps}(L+V^2W^\eps)
             \ \subseteq\ \Ot_{d,\eps}(L+W^{2d+\eps}).
\]
It returns an optimum with the original option identifiers
or correctly reports infeasibility.
\end{theorem}
Since $W\le V$, choosing the internal allowance $\eps/d$
also gives $\Ot_{d,\eps}(L+V^{2+\eps/d})$. The important
feature is that reading the input and working on the reduced
instance contribute separate terms. The constants make the
algorithm primarily of theoretical interest.

\begin{example}[What the volume measures]
Let the two menus, with entries written as (column, profit), be
\[
 S_1=\{((0,0),0),((4,1),7)\},\qquad
 S_2=\{((0,0),0),((2,2),5)\}.
\]
Take $u_1=2$, $u_2=1$ and capacity $(6,3)$. Two nonzero
choices from the first class exceed the first capacity. One
nonzero choice from each class uses exactly $(6,3)$ and earns $12$,
which is optimal. Here $V=4\cdot2=8$, whereas $W^2=16$.
Increasing $u_1$ to $2^{40}$ leaves the optimum and $V$ unchanged.
The output now contains $2^{40}-1$ zero choices from the first
menu, represented by one binary count. Expanding the copies before
the reduction would lose the additive input bound.
\end{example}

\smallhead{What is additive}
For fixed $d$ and $\eps$, the input contributes $\Ot(L)$ once.
The cost of processing the reduced instance is bounded separately.
For example, when $d=2$, $W_1=W$ and $W_2\le\sqrt W$, the volume
term is at most $W^{3+3\eps/4}$. Indeed, use the allowance $V^{2+\eps/d}$ and substitute
$V\le W^{3/2}$. A bound of the form
$L^c V^{2+\eps/d}$ would multiply both costs. The sharper product form keeps the individual row ranges.

\smallhead{From one capacity to several rows}
With several rows, controlling a single coordinate at a time
can miss a cancellation between coordinates. Our partition
controls sums of differences and their squares. The second
estimate lets us choose a linear combination of rows after
constructing the partition. The bound on profit differences
enters later, when the algorithm counts numerical scales.
\begin{example}[Cancellation in several rows]
For an integer $w\ge3$, consider $w-2$ switches of each of the
two types $(w,1)$ and $(-(w-1),-1)$, on distinct labels.
Their sum is $(w-2,0)$. Applying all switches of the first type
before the others reaches first coordinate $w(w-2)$. Even
bounding each coordinate separately can discard useful information.
For the row $(1,-w)$ every switch of the first type has scalar
contribution zero. This is one reason to balance linear combinations
of rows, as we do in Section~\ref{sec:uniform}.
\end{example}

\smallhead{Comparison}
Pawlewicz~\cite{paw} studies the one-row problem.
Grage, Jansen and Schumacher~\cite{gjs} analyze multidimensional
convolution. Here the class equations add one row per class
to the resource constraints. Chen, Huang, Mao and
Zhang~\cite{ch} give a reduction to few labelled options and a
geometric algorithm for multiple-choice integer programming.
Their Theorems 1.1 and 1.2 give additive input dependence with
coefficient powers $3d+\eps$ and $(1+\rho)d+\eps$ respectively,
where $\rho$ is an exponent for witnessed min-plus convolution.
Their Theorem 1.4 attains $2d+\eps$ with a polynomial input
multiplier. Our input term is additive and nearly linear.
For the same short-profit convention their Corollary 1.3
gives coefficient exponents $2.99986d$ deterministically
and $2.9602d$ with bounded error. The results here concern
fixed $d$. 

Chen, Mao and Zhang~\cite{cm} develop a sampling method for
scheduling on a fixed number of machines. In their application
each job has a bounded number of options, and switches have
at most two nonzero entries. Their theorem on schedules does
not apply to the menus considered here. We use their prediction
and pruning method, including the projected cover of their
Lemma 6.1. We call the paper \CM\ throughout. All references to
its numbering concern version 1. Section~\ref{sec:stars}
proves the statements on surviving stars, and
Section~\ref{sec:width} proves the width alternative.
We retain the projected cover as an explicit input.

\smallhead{Precisely what is assumed}
The cover hypothesis is used twice, to form the list of
predictions and to discard partial assignments. Its hypotheses
and both conclusions are stated in Appendix~\ref{sec:prune}.
The product LP hypothesis supplies an optimal basic solution
and supporting prices, or a certificate of infeasibility,
with the time bounds used in Section~\ref{sec:kernel} and
Appendix~\ref{sec:size}. In particular, polynomial solvability
of an arbitrary LP would not justify a nearly linear input term.
Theorem~\ref{th:goal} is conditional on these two inputs.
The proof of the reduction from the optimization problem
to these inputs is assembled in Section~\ref{sec:overviewcost}.

\smallhead{Why the method can save a factor $V$}
Suppose we had a list of about $V$ complete assignments and one
of them agreed with an optimum except on a few labels. We partition
the labels so that on at least one partition the close
prediction needs at most one correction in each part. There
are $O_d(V)$ possible weight changes for this correction.
Thus the restrictions of all predictions to one part give
about $V^2$ proposals, even for long menus. After pruning
to about $V$ states we can afford all pairs when joining
two parts. Three questions remain.

\begin{enumerate}
\item How can we choose the partition without losing the
balance supplied by random sampling? We represent the changes
between \emph{all pairs} of predictions by rectangles of
time indices. Within each rectangle we balance both signed
differences and their squares. This controls the error in
every direction, including directions chosen later by the
algorithm.
\item How can we reduce the proposals back to about $V$ states?
We fix a small number of labels in selected directions before using
a fractional improvement. This makes the improvement valid even
when some options used by a state have been deleted. A construction
with one reference option per menu suffices for the integral
rounding step.
\item How can we find the single corrections without scanning
$O(V^2)$ options for each of $V$ predictions? We construct the
predictions along a tree. A movement bound for solutions of
adjacent linear programs allows a traversal with about $V$
single-label changes in total. Each change costs at most $O_d(V)$
option updates.
\end{enumerate}
A count of terminal states alone does not control these
operations. The main changes to the scheduling approach are
Lemmas~\ref{le:guard}, \ref{le:star} and~\ref{le:reserve},
the partition in Section~\ref{sec:partition}, and
Theorem~\ref{th:edits}. A deterministic tie bound is
given in Lemma~\ref{le:ties}.

\smallhead{Reading guide}
Sections~\ref{sec:kernel}--\ref{sec:overviewcost} give the main
algorithm and the cost calculation. The appendices establish
the geometric statements used in that calculation. A reader
interested first in the new partition can start with
Section~\ref{sec:partition} and the table below.

\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule Symbol & Meaning\\\midrule
$L,N$ & input length in bits and number of labels in the kernel\\
$W_j,V,W$ & row ranges, their product and their maximum\\
$p,\Delta$ & $\max\{2,W\}$ and the internal exponent allowance\\
$\cD,n_{\rm pred},E$ & prediction list, its length and its edit count\\
$H_0,H_2$ & promised error radius and allowed edits after a merge\\
$B_0,B_1$ & geometric scales for prediction and pruning\\
$S,D$ & signed switches from a base and all signed switches\\
$m,m_{\rm all}$ & sizes of $sS$ and $sD$\\
$\Lambda,\Lambda_*$ & lifted lattice and surviving core lattice\\
$F,\Gamma$ & horizontal projection and its image lattice\\
\bottomrule
\end{tabular}
\end{center}
\smallhead{From a local replacement to an optimum}
Fix an integer cost threshold. The proof follows a feasible
assignment of cost at most this threshold when one exists.
A prediction is a complete choice of options used as a reference.
It can violate the aggregate equations. Its purpose is to put all
the differences from a good assignment on a few labels. For a
partition separating those labels, each leaf then needs only one
change. At a join the two children use disjoint sets of labels,
so their actual contributions add. A pruning operation has to
preserve the existence of a completion at the threshold. In
particular, a surrogate used to classify entries cannot replace
the actual column in the final feasibility test. At the root
there are no remaining labels to complete. These implications
explain why the proof treats prediction, separation, pruning and
the count of states as distinct tasks.

\section{Preparing a cost test}\label{sec:kernel}

Write $c_i=-\pi_i$. Merge identical columns in one menu, keeping
a cheapest original witness. Translate columns and costs within
each class, adjusting the target and recording the constant
objective offset. For signed data one can first subtract an entry
of shortest bit length separately in each row. This costs nearly
linear time even for long offsets. Check each capacity against
the sum of row minima and cap an inequality at the sum of row
maxima. Add a menu $\{0,e_j\}$ of cost zero with multiplicity
equal to the remaining capacity above the sum of minima in
each inequality row. Now all rows are equalities.

\begin{lemma}[Sparsity at the input]\label{le:kernel}
In $\Ot_d(L+V^2)$ time for short profits one can reject or
obtain an equivalent optimization instance with target $T$,
$N=O_d(V^2)$ labels and $O_d(V^2)$ options. Each label has
a distinguished option $a_j^0$, called its baseline. For
\[
        K_0=(d+1)\prod_{h=1}^d(4dW_h+1),\qquad K_1=K_0+d
\]
some optimum, if feasible, differs from baseline at most $K_1$
times. Each nonzero displacement from baseline occurs on at
most $K_1$ labels.
\end{lemma}
\begin{proof}
Use the basic product linear program and the implementation
of Chen, Huang, Mao and Zhang~\cite[Lemmas 2.1--2.3 and Appendix A]{ch}.
The fractional variables give option counts in each
class. The class totals and $d$ rows imply at most $d$ positive
variables in excess of one per class. Take integer parts and
distribute the remaining class mass uniformly over its residual
copies. The latter number is integral and smaller than the number
of positive variables in the class. There are at most $d$ such
fractional copies in all. Other copies have their LP baseline.

Among integer optima minimize the number of changed integral
copies. List their displacements and the deviations on the
fractional copies from their fractional means. The list sums
to zero. After scaling row $h$ by $1/W_h$, Steinitz's
lemma~\cite{steinitz} puts the partial sums in $[-d,d]^d$.
Record the number of fractional terms used and the integral
part of the prefix, meaning the sum on integral copies alone.
The latter has unscaled entries of magnitude at most $2dW_h$.
Two equal records give a nonempty interval of integral switches
of sum zero. Performing them at the LP optimum shows that their
cost is nonnegative. Undoing them contradicts the choice of
integer optimum. This gives the bound $K_0$.

For each displacement retain its $K_0$ cheapest switches from
distinct integral labels, or all if fewer exist. If the chosen
optimum uses an omitted switch, at most $K_0-1$ other labels
have changed. Some retained switch is available on an unchanged
label. Exchange the switches and repeat. Keep every option on
the fractional copies, choosing a positive LP support option as baseline on each.
Fix unused copies, saving their offsets. For binary totals,
truncate each integral batch at $K_0$ for the candidate lists,
using the same initial label numbers in all lists from that
batch. Only retained switches need expansion. There are at
most $\prod_h(2W_h+1)=O_d(V)$ displacements. This proves both
sparsity assertions, including the one per displacement.
\end{proof}

\smallhead{The large-input branch}
Let $p=\max\{2,W\}$. If $L>p^{2d^2+4d+4}$, use a direct
dynamic program on the kernel. Write $v_i(a)$ for a column
after subtracting its baseline. Initialize $D_0(0)=0$ and
$D_0(y)=+\infty$ elsewhere. For each successive label set
\[
       D_i(y)=\min_a\{D_{i-1}(y-v_i(a))+c_i(a)\}.
\]
An attaining option stores a predecessor. The last choice
in any solution accounts for one term of this minimum, and
each finite term extends a feasible partial assignment. At
the end read the target after subtracting the baselines.
Each coordinate of a partial sum lies in $[-NW_j,NW_j]$,
so there are $O_d((N+1)^d V)$ states per layer. Summing
the transition costs over all options gives
$\Ot_d(V^2(N+1)^d V)=\Ot_d(V^{3+2d})$.
The exponent of the displayed direct bound on $p$ is
$2d^2+3d$, so it is paid by the input in this case.
Thus every kernel cost difference has $O(\log p)$ bits in the
remaining analysis. Check residual targets against the kernel
extrema. Empty kernels and bounded $p$ are solved directly.

\smallhead{Nonnegative short costs}
Fix an integer bound $U$ on the residual cost in the
range of sums of the kernel minima and maxima. Before
this test center each kernel menu at its own baseline
for both weights and costs, keeping the offset. Let
$\lambda$ be an LP dual price, with sign chosen so that
$c_j(a)-\lambda w_j(a)$ is minimized on each LP support.
One can use the price of the original product LP, since the
retained LP solution is still optimal after removing the fixed
contributions. Equivalently solve the reduced LP. Put
\[
 q_j(a)=c_j(a)-\lambda w_j(a)-
              \min_{z\in S_j}\{c_j(z)-\lambda w_j(z)\},\qquad
 f=\lambda T+\sum_j\min_{z\in S_j}\{c_j(z)-\lambda w_j(z)\}.
\]
Thus $\sum_j q_j(x_j)=c(x)-f$ at $T$. A price with a
polynomially bounded common denominator and numerators exists
by fixed-dimensional LP duality applied to option differences,
after centering the kernel. Clear the common denominator $D_0'$
and put $q'_j=D_0'q_j$ and $U'=D_0'(U-f)$. Reject if $U'<0$.
Delete options with $q'_j>U'$, rejecting empty menus. We keep
the notation for the original baselines even if deleted.

Assign a distinct positive integer identifier $i$ to each
labelled option, using the numbers $1,\ldots,n_0$. Fix a rational
$0<\Delta<\min\{1,\eps/d\}$, put $b_1=\Delta/(1000(d+1))$
and $b_0=b_1/20$, and choose a constant integer
$h_0>100d/b_0$. These powers will also set the two scales
in Section~\ref{sec:loss}. Set
\[
  D_{\rm dig}=1+2h_0 n_0^{2h_0},\qquad
  r(i)=\sum_{t=1}^{2h_0} i^t D_{\rm dig}^{\,t-1},
       \quad M=D_{\rm dig}^{2h_0},\quad N'=N+2h_0 .
\]
For an option $a$ of label $j$ with identifier $i$ use
\begin{equation}\label{eq:fine}
 c^0_j(a)=\frac{q'_j(a)+
       {\bf1}_{a\ne a_j^0}/(4N')+r(i)/(16(N')^2 M)}
                   {\max\{1,U'\}} .
\end{equation}
Only surviving options need this cost. It is nonnegative
and at most two. At fixed target the priorities are cost,
number of changes and then the sum of the $r(i)$. Indeed
the total lowest-priority term inside the numerator is
less than $1/(16N')$, and the two lower priorities together
contribute less than one. The same separation holds
when comparing sums of at most $2h_0$ options on either
side. All costs use $O_{d,\Delta}(\log p)$ bits. The
purpose of the power sums is to bound the number of ties
at any price. They need not make all complete costs distinct.

Use the lexicographically least assignment in label order
to settle remaining ties, with any fixed order of the
options at each label. A yes instance has a preferred
assignment $x^*$ at $T$ of total initial cost at most two
and distance at most $K_1$ from baseline. Every restriction
of $x^*$ is the preferred minimizer at its own weight
under this ordering. Substitution preserves a strict
lexicographic comparison, even if the labels of the
restriction are interleaved with the remaining labels.

The algorithm seeks this assignment on a yes test.
On a no instance no verified assignment can pass the
original threshold. The proof specifies all tests without
using the unknown assignment, which serves only to prove
that at least one path succeeds.

\section{What the geometric procedure must provide}
\label{sec:interfaces}
The following four properties separate the algorithm on
predictions from the geometry that constructs and prunes
them. The proof of each property is in the indicated appendix.
Let $\ell=10+\ceil{\log_2(2Np)}$, $B_i=\ceil{p^{b_i}}$
for $i=0,1$, $H_0=B_0\ell^6$ and $H_2=\ceil{p^{b_1/3}}$.
A distance counts labels with different choices.
\begin{enumerate}
\item On a yes test, the dictionary $\cD$ contains a
prediction within $H_0$ of $x^*$. Each prediction passes the
weight, cost and baseline tests at the end of
Appendix~\ref{sec:prune}. These tests bound its normalized
weight error in every original row by $H_0$, its initial
cost by $2+2H_0$ and its changes from baseline by $K_1+H_0$.
\item The list can be visited with $\Ot(Vp^{\Delta/4})$
single-label changes by Theorem~\ref{th:edits}. Updating
the available switches at one change takes $\Ot(V)$ work.
\item At a node of a partition tree, a proposed assignment
can be discarded if it has a strictly better replacement
at the same original weight. Appendix~\ref{sec:keys} proves
the deletion rule, using the uniform estimate in
Section~\ref{sec:uniform}. This is the reason for balancing
squared differences.
\item The number of predictions and the number of distinct
weights kept at a node are each $\Ot(Vp^{\Delta/5})$ by
\eqref{eq:sum}. This bound applies also when the tested
threshold has no feasible witness.
\end{enumerate}
The first property concerns existence. The remaining three
are what allow a deterministic search for a witness within
the stated time.

\begin{figure}[ht]\centering\small\setlength{\unitlength}{1mm}
\begin{picture}(145,35)
\put(1,22){\framebox(38,11){\shortstack{Prediction list\\and edits}}}
\put(39,27){\vector(1,0){11}}
\put(50,22){\framebox(43,11){\shortstack{Balance pairs\\and their squares}}}
\put(93,27){\vector(1,0){11}}
\put(104,22){\framebox(40,11){\shortstack{Try one change\\per leaf}}}
\put(124,22){\vector(0,-1){9}}
\put(104,2){\framebox(40,11){\shortstack{Keep the best\\at each weight}}}
\put(104,7){\vector(-1,0){11}}
\put(50,2){\framebox(43,11){\shortstack{Prune by strict\\improvement}}}
\put(50,7){\vector(-1,0){11}}
\put(1,2){\framebox(38,11){\shortstack{Join children\\or test the root}}}
\end{picture}
\caption{The top row is prepared once per tree. Repeat the
bottom row after each join. A deletion must preserve the
preferred restriction at its original weight.}
\end{figure}
\section{Deterministic partitions for all pairs of predictions}
\label{sec:partition}

A \emph{sample} in what follows is the set of labels in
a node of a binary partition tree. There is no random
choice. We first prove a general balancing statement
for an ordered list of predictions. Then we give the
rules for constructing the tables. The analysis of the
pruning step continues in Section~\ref{sec:keys}.

\subsection{An elementary signing algorithm}\label{sec:sign}
Suppose a sparse rational matrix has squared row norms
at most one, with polynomially many rows and columns in
$p$ and polylogarithmic bit lengths. We can sign its
columns so every signed row sum has magnitude $O(\ell)$,
in time linear in the number of entries listed plus
the dimensions, up to logarithmic factors.

Here is a proof including the precision requirement.
Give each row two weights initially one. For a coefficient
$a$ and the next sign $\sigma$, multiply its two weights by
\[
           \frac{1\pm \sigma a/2+a^2/4}{1+a^2/4}.
\]
The two possible signs average to a multiplier of one
for each weight. Choose the sign whose total weight is
smaller, inspecting only the incident rows. To implement
this with short numbers, round each candidate new weight
up to a common dyadic mesh of width at most
$1/(4+4n_{\rm inc})$, where $n_{\rm inc}$ is the total
number of nonzero entries. Choose the smaller rounded total.
The final total is at most twice the row count plus one.
All intermediate weights satisfy the same bound. Since
$1+x+x^2\ge e^x$ for $|x|\le1/2$ and $1+x^2\le e^{x^2}$,
each final weight dominates
$\exp(\pm\sum_j \sigma_j a_j/2-\sum_j a_j^2/4)$.
This proves the assertion and the bit bound.

A useful vector form follows. For each of many groups
let $a_j$ be fixed-dimensional rational vectors attached
to distinct labels of the group, with a known sign
$\epsilon_j$ at each incidence. In our application the
entries use common denominators of polylogarithmic length.
There is one simultaneous choice of label signs $\sigma_j$
such that, for every group and every real row $v$,
\begin{equation}\label{eq:vectorbalance}
 \left|\sum_j\sigma_j\epsilon_j va_j\right|
            \le C\ell\sqrt{\sum_j(va_j)^2}.
\end{equation}
Apply Gram--Schmidt to the constant number of coordinate
rows of the group, omitting zero rows, using rational
orthogonalization without normalizing by square roots.
Divide each resulting row by a power of two between its
norm and twice that norm, and apply the signing procedure
to all groups together, incorporating the incidence signs.
Each signed functional on a unit vector of an orthogonal
basis is $O(\ell)$. Cauchy--Schwarz in this fixed-dimensional
row space proves \eqref{eq:vectorbalance}. The arithmetic
uses only a constant number of orthogonalization steps
and inner products on common denominators. The work is
quasilinear in the total group membership.

\subsection{Rectangles of time indices}\label{sec:rect}
Let $D_1,\ldots,D_{n_{\rm pred}}$ be the complete predictions in
traversal order. Put $n_{\rm pred}=|\cD|$. Suppose there are $E$ single-label edits in the
traversal, including intermediate steps. For one label
$j$ let $f_j$ count these edits. If $f_j=0$ there is
no difference between predictions on that label.
Otherwise the sequence $D_i(j)$ has at most $f_j+1$
maximal constant runs. For a pair of times $i,i'$ set
\[
     u_j(i,i')_h=
       \frac{w_j(D_i(j))_h-w_j(D_{i'}(j))_h}{W_h},
        \qquad h=1,\ldots,d.
\]
Let $a_j(i,i')$ be the vector consisting of
\[
 u_j,\qquad (u_{j,h}u_{j,l})_{1\le h,l\le d},
                  \qquad {\bf1}_{D_i(j)\ne D_{i'}(j)} .
\]
This choice allows us to control linear forms, their
squares and disagreement counts using the same signs.

\begin{lemma}[Representation of all pairs]\label{le:rectangle}
The vectors of all pairs of times can be represented
by $\Ot(E^2)$ incidences of labels and rectangles.
For each fixed pair the nonzero label contributions
partition into $O(\log^2(2n_{\rm pred}))$ groups from this representation.
\end{lemma}
\begin{proof}
Use a complete binary interval tree on the time indices,
padding to a power of two. For label $j$ and an ordered
pair of its runs of different values, decompose both runs
into disjoint maximal tree intervals. A run uses at most
two such intervals per depth. Insert $j$ and its vector
in the list for every Cartesian product of the two
decompositions. A time pair belongs to just one such
product for this label. Across all labels its rectangles
are pairs of ancestors of its two time indices, so there
are $O(\log^2(2n_{\rm pred}))$ of them. Their label lists are
disjoint for this pair. Finally
\[
 \sum_{j:f_j>0}(1+f_j)^2\le 4\sum_j f_j^2\le 4E^2 .
\]
Generate the runs by scanning the edit list between
successive outputs. Intermediate changes not visible
at an output may simply be omitted. This proves both
storage and construction bounds.
\end{proof}

\begin{example}[A rectangle]
For eight predictions suppose the values of one label
are $a,a,a,b,b,b,b,a$. The run $[1,3]$ decomposes as
$[1,2]$ and $[3,3]$, while $[4,7]$ decomposes as
$[4,4]$, $[5,6]$ and $[7,7]$. Their product gives six
rectangles. The pair $(2,6)$ receives the change from
$b$ to $a$ precisely in $[1,2]\times[5,6]$. The same
label is absent from every list queried at $(2,8)$,
since the two options coincide. This cancellation is
important when a label changes many times in the traversal.
\end{example}

\subsection{Simultaneous separation and balance}
Let $q_0$ be the least power of two larger than
$1+\binom{H_0}{2}\ceil{\log_2(2N)}$, rounding $H_0$
up if necessary. Thus $q_0=\Ot(p^{2b_0})$.
Work over $\F_{q_0}$ with a binary basis. Encode label
$j$ by a polynomial $P_j$ whose nonconstant coefficients
are its identifier bits, starting with degree one, and
whose constant term is zero. Its degree is at most
$\ceil{\log_2(2N)}$. For each field element $a$ use
the coloring
\[
                   \chi_a(j)=P_j(a)+z_j .
\]
The offsets $z_j$ are the same in all colorings. Whatever
their values, two different labels collide on at most
$\ceil{\log_2(2N)}$ seeds since their polynomial difference
remains nonconstant. Consequently for every set of at
most $H_0$ labels one coloring separates it. A binary
field representation can be found by testing monic
polynomials for factors up to half their degree, in
$\Ot(q_0^2)$ time or less.

For each seed consider the complete binary tree on
the bits of the color. Choose the offset bits from
most significant to least significant, simultaneously
for all seeds. Constant labels can have zero offsets.
At a depth, each seed and each rectangle list gives
one group for each nonempty intersection of that list
with a current tree node for that seed. The group has
the vectors of the rectangle. The known incidence sign
is $(-1)$ raised to the next bit of $P_j(a)$.
The unknown sign is $(-1)$ raised to the next common
offset bit of label $j$. Addition in the binary basis
is bitwise exclusive-or. Hence the signed sum in
\eqref{eq:vectorbalance} is exactly the difference
between the sums in the two children.

For a fixed pair of times the contributing groups in any
split are disjoint by Lemma~\ref{le:rectangle}. Sum
\eqref{eq:vectorbalance} over these groups and apply
Cauchy--Schwarz. This costs a factor $O(\log(2n_{\rm pred}))$.
For any scalar contribution $z'_j$ obtained by a linear
form on the vector $a_j(i,i')$, the discrepancy between
the two children of a node $I$ is thus at most
$\ell^{O(1)}\sqrt{\sum_{j\in I}(z'_j)^2}$.
A child gets half the parent sum plus or minus half the
discrepancy. Iterating and bounding each square sum by
the full square sum, a geometric series yields, for
every node $I$ at depth $l$ and $\theta=2^{-l}$,
\begin{equation}\label{eq:partbalance}
 \left|\sum_{j\in I}z'_j-\theta\sum_{j=1}^N z'_j\right|
    \le \ell^{O(1)}\sqrt{\sum_{j=1}^N(z'_j)^2}.
\end{equation}
The value $\theta$ is the fraction of leaves below the
node, regardless of the number of labels there.
The bound holds for every linear form simultaneously.
Each incidence is used once per seed at a depth. The
total construction time is
\begin{equation}\label{eq:partwork}
             \Ot(q_0(E^2+N+n_{\rm pred})+q_0^2).
\end{equation}

\subsection{How to merge without knowing the right prediction}
\label{sec:merge}
Use each of the $q_0$ trees separately. For any one of
its nodes $I$, a state on $I$ stores an actual assignment,
its original weight and cost, and a prediction with at most
$H_2$ edits on $I$. At equal weight keep a preferred
assignment, using cost \eqref{eq:fine} and then the
lexicographic order. When the assignments agree, either
record of the prediction can be kept.

\begin{enumerate}
\item At a leaf try the restriction of \emph{each} prediction
and all single switches, using only the best switch per
nonzero displacement from that prediction. Settle ties by
the resulting assignment. This gives $O_d(V)$ proposals
per prediction. An empty leaf allows the empty assignment.
\item At an internal node try every pair of retained child
states. On the disjoint union take their combined assignment.
Keep the left child's prediction as the reference. If the
combined assignment differs from that prediction on more
than $H_2$ labels of the union, discard the pair.
\item At all nodes merge equal weights as above and
apply the geometric pruning of Section~\ref{sec:keys}.
At the root inspect the state at target $T$.
\end{enumerate}
Each state inherits its prediction from the leftmost
leaf under it, where it has at most one error. This
property concerns the actual restriction to that leaf.
It holds for whichever representation survives merging.

\begin{lemma}[Protection in a separating tree]\label{le:batch}
Suppose $D_*$ differs from $x^*$ on at most $H_0$ labels.
In a tree separating those labels, the restriction of
$x^*$ passes the distance test at every node, provided
the child restrictions are retained. The claim holds
for any representations of those child restrictions.
\end{lemma}
\begin{proof}
At a leaf the true restriction is generated from $D_*$
with at most one switch. A better switch of the same
displacement would give a better choice at that leaf's
weight, contradicting the substitution property. Thus
the displacement lists suffice.

For a merge of the correct restrictions let $D$ be the
prediction inherited from the left child and $I_0$ its
originating leaf. On $I_0$ it differs from $x^*$ at most
once. Thus $D$ and $D_*$ disagree at most twice there.
If their full distance is $t$, applying
\eqref{eq:partbalance} to the disagreement indicator gives
\[
       t/q_0\le 2+\ell^{O(1)}\sqrt t,\qquad
                  t=O(q_0^2\ell^{O(1)}).
\]
For example, absorb half of $t$ after multiplying by
$q_0$ and using $ab\le(a^2+b^2)/2$. The full distance
between $D$ and $x^*$ is at most $t+H_0\le H_2$ for
large $p$, since $4b_0=b_1/5<b_1/3$. Its distance on
the union is no greater. Even an empty originating leaf
satisfies this calculation. No factor is lost with the
height of the tree.
\end{proof}

Every admitted proposal has initial cost at most
$2+2H_0+2H_2=O(B_1)$ by nonnegativity and the prediction
filter. It changes at most $K_1+H_0+H_2$ baselines.
In pruning discard a node with more than
$K_1+B_1\ell^5$ missing original baselines, by
Lemma~\ref{le:loss}.

\subsection{A uniform bound on the original rows}\label{sec:uniform}
For a pair of predictions write $u_j=u_j(i,i')$.
Fix any real row $v$ with $\|v\|_\infty\le1$ and put
$x_j=vu_j$, $Q=\sum_j x_j^2$ and $Q_I=\sum_{j\in I}x_j^2$.
The square $x_j^2$ is a linear form on the tensor coordinates
of $a_j(i,i')$. Applying \eqref{eq:partbalance} to $x_j$
and $x_j^2$, and using $|x_j|\le d$, gives
\[
 \left|\sum_{j\in I}x_j-\theta\sum_j x_j\right|
      \le \ell^{O(1)}\sqrt Q,\qquad
 \theta Q\le Q_I+d\ell^{O(1)}\sqrt Q .
\]
As $\theta\ge1/q_0$, the second inequality implies
$\sqrt Q\le\sqrt{q_0 Q_I}+d q_0\ell^{O(1)}$.
The dictionary filter gives $|\sum_j x_j|\le 2dH_0$.
Moreover $Q_I\le d\sum_{j\in I}|x_j|$. Using
$ab\le\lambda_s a^2+b^2/(4\lambda_s)$ with
$\lambda_s=p^{-b_1/10}$ now bounds the signed sum on
$I$ by
\[
        \lambda_s\sum_{j\in I}|x_j|
               +O_d(H_0)+(q_0/\lambda_s)\ell^{O(1)}.
\]
For two admitted states on $I$ let $u'_j$ be the difference
of their actual normalized original contributions. The two
edit lists alter at most $2H_2$ terms, each by $O_d(1)$.
Since $q_0/\lambda_s=\Ot(p^{b_1/5})$, we have proved
\begin{equation}\label{eq:sampling}
 \left|\sum_{j\in I}v u'_j\right|
 \le C_d\lambda_s\sum_{j\in I}|v u'_j|
                       +p^{b_1/3}\ell^{O_{d,\Delta}(1)} .
\end{equation}
The additive error divided by $B_1$ decreases polynomially.
The row can be selected after all restrictions. Balancing
only the $d$ coordinate sums would give no such control
for a row on which the coordinate contributions almost
cancel.

\section{Combining the bounds}\label{sec:overviewcost}
For the following calculation let
$k_*=\ceil{10(d+1)/b_0}$ and
$\alpha=(b_0/(10^5(d+2)))^3$. These constants control the
rank and the number of summands, respectively. Their use in
the recursion is explained in Appendix~\ref{sec:loss}.
\begin{proof}[Proof of Theorem~\ref{th:goal}]
Fix a yes threshold. By the protected-path proof,
Lemma~\ref{le:ties} and \eqref{eq:sum}, the dictionary
has polynomial size and a prediction $D_*$ within $H_0$
of the preferred assignment. Construct all the partitions
of Section~\ref{sec:partition}. At least one separates
its differing labels. Induct up that tree. At each leaf
and subsequent merge, Lemma~\ref{le:batch} ensures the
preferred restriction is generated. Equal-weight merging
preserves the preferred restriction by substitution.
Equation~\eqref{eq:sampling} holds in every tree, so
the geometric deletion proof applies and the preferred
restriction cannot be pruned. The root therefore supplies
$x^*$ at the original target. On a no test no verified
witness exists. If the dictionary is empty the test can
immediately answer no.

For clarity the following bounds apply per partition
tree node, suppressing logarithms and fixed constants.
The same geometric bound pays for the dictionary once.
\begin{center}\small
\begin{tabular}{@{}p{.53\linewidth}l@{}}
\toprule
Operation & Upper bound \\
\midrule
Active scans and reserve calculations
from \eqref{eq:worknode} &
$V^2p^{2\Delta/5+8\alpha k_*+b_1+10\alpha}$\\
Computing all single changes at a leaf &
$V^2p^{\Delta/4}$\\
Prediction totals over all pruning nodes &
$V^2p^{\Delta/4+\Delta/5}$\\
All pairs, edits, merging and individual visits &
$V^2p^{2\Delta/5+b_1/3}$\\
\bottomrule
\end{tabular}
\end{center}
For the first line use the sum of the active lengths and
the square of the sum of $m_A$. For the third multiply
Theorem~\ref{th:edits} by the node count in
\eqref{eq:sum}. For the last line each leaf gives
$O_d(V|\cD|)$ proposals, and an internal node tries at
most $\Ot(V^2p^{2\Delta/5})$ pairs by the state bound.
Each proposal follows one geometric path of length
$O(\ell)$ at cost $\Ot(1+H_2)$ per visit beyond shared
work. The claimed estimate includes all failed pairs.

The partition construction itself takes
$\Ot(V^2p^{\Delta/2+2b_0})$ by \eqref{eq:partwork}
and Theorem~\ref{th:edits}. There are $q_0$ trees with
$2q_0-1$ nodes each, or $\Ot(p^{4b_0})$ nodes in total.
Every exponent in the table plus $4b_0$ is strictly below
$\Delta$ by the initial choices. This proves an
$\Ot(V^2p^\Delta)$ bound per threshold. The size estimates
also apply to unsuccessful searches. Dictionary nodes
are required to pass the reference tests, including
the additional parent box, and sample nodes obey
\eqref{eq:sampling} without any assumption of feasibility.

Integral binary search on the kernel costs needs
$O(b+\log(2V))$ tests, using an initial upper bound from
the sum of the menu maxima to check feasibility. The
common input reduction and the final expansion of counts
cost $\Ot_d(L+V^2)$ once. Since $p\le 2W$ and
$\Delta<\eps$, the resulting bit cost is
$\Ot_{d,\eps}(L+V^2W^\eps)$.
\end{proof}
\section{Scope and further questions}
The coefficient term for $d=1$ is $W^{2+\eps}$ and for
$d=2$ it is $W^{4+\eps}$. The product formulation gives
a smaller estimate for unequal row ranges. No menu length,
number of classes or number of different menus multiplies
this term. The algorithm is deterministic and does not
require fast arbitrary min-plus convolution.

The power $2$ in $V$ comes from trying all pairs of retained
entries when merging, and also from constructing the
rectangles for the partition. Reducing the first cost alone
would therefore leave the upper bound unchanged. The two
operations use different data. The first is a minimum over
compatible assignments. The second refers only to the
changes between predictions before any merge takes place.

For arbitrary binary profits $b$ can be comparable to $L$.
The denominator bound used to count cost changes is then
no longer necessarily polynomial in $p$, and scalar
arithmetic cannot be charged as polylogarithmic work.
A bound with a multiplicative factor depending on $b$
does not imply the same additive bit bound on those inputs.

\smallhead{Open questions}
For the optimization problem, can the dependence on precision be removed without a promise on
the LP gap or on relative separation? Can one process both the
rectangles and the joins in truly subquadratic time in $V$?

\clearpage\appendix
\section{Regular choices and losses}\label{sec:loss}

\subsection{Two applications of the same recursion}
The dictionary recursion works on the full set of labels. It
must produce some prediction close to $x^*$, without knowing
$x^*$. A path in its proof follows $x^*$. The pruning recursion
works on a sample of labels and an explicit list of assignments
on that sample. Each assignment follows one path until it is
deleted or retained. The algorithm may delete a table entry
if it proves a strict improvement at the same sample weight.
This is safe since every restriction of $x^*$ is optimal
at its own weight and also wins every remaining tie.

Recall that $\ell=10+\ceil{\log_2(2Np)}$.
With $\Delta$ as chosen in Section~\ref{sec:kernel}, use
\[
 b_1=\frac{\Delta}{1000(d+1)},\quad b_0=b_1/20,\quad
 k_*=\ceil{10(d+1)/b_0},\quad
 \alpha=\left(\frac{b_0}{10^5(d+2)}\right)^3,\quad
 s=\ceil{p^\alpha}.
\]
The two scales are $B_0=\ceil{p^{b_0}}$ for the dictionary
and $B_1=\ceil{p^{b_1}}$ for pruning. The letter $B$ denotes
the current scale. Constants in all estimates may depend
on the fixed parameters. In particular any fixed power of
$\ell$ is $o(s)$. The choices below are made in the order
given in Section~\ref{sec:size}. Only one score threshold
is needed, regardless of the number of options.
\[
      R=s^2\ell^A,\qquad
      \delta=\ell^{-K_{\rm dep}},\qquad A>K_{\rm dep}+30 .
\]
Integer thresholds can be rounded upward. We assume $p$
sufficiently large throughout the estimates.

At a node, $Y_j$ is a nonempty subset of the menu of label
$j$. Its options are called regular. The sets only decrease.
A label is \emph{exceptional for $x$} if $x_j\notin Y_j$.
Choose one base $a_j\in Y_j$ per label, common to all entries
of a node. The surrogate $\bar x$ uses $x_j$ when regular and
$a_j$ otherwise. We can replace the bases at a node. This
changes the surrogate only at exceptional labels. A base is
a local choice and can be different from the original baseline.

\smallhead{Coordinates}
We write $X$ for the current horizontal sum in $\R^k$ and $C$
for the current cost. Initially divide weights in row $h$ by
$W_h$, and keep independent coordinate rows on the switch span.
Use $c^0$ as cost. All coordinates can be translated by
subtracting a common assignment, with targets and centers
translated as well. A switch is any change between two regular
options of one label. Its original vector is the integral change
before normalization. At each step we maintain linear maps on
switches
\begin{equation}\label{eq:recovery}
 \Delta X^{\rm orig}=P_0\Delta X,\qquad
 \Delta c^0=\rho\,\Delta C+u_0\Delta X,\qquad 0<\rho\le1,
\end{equation}
where $X^{\rm orig}$ means all the original normalized rows.
Thus a strict improvement in $C$ at fixed $X$ is an improvement
in $c^0$. Every current horizontal increment depends only on
the original vector. Every signed zero sum of at most $2s$
original switches induces a zero sum of current increments.
We prove preservation under the only nonlinear step in
Section~\ref{sec:width}.

Let $\Gamma$ be the lattice of the current horizontal switches,
of full rank $k$ in the working coordinates. Define
$\Vol=2^k/\det\Gamma$ for $k>0$ and $\Vol=1$ for $k=0$.
Initially $\Vol\le 2^d V$. A unit row has infinity norm one.
Write $v_j(z)=(X_j(z),C_j(z))$ and
\[
 K=\sum_j\conv\{v_j(z):z\in Y_j\}+\{(0,t):t\ge0\}.
\]
An admissible row $w=(u,-\xi)$ has $\xi\ge0$, so the support
$h_K(w)=\sum_j\max_{z\in Y_j}wv_j(z)$ is finite. We use
$\cB$ for a unit cube in the relevant dimension.

\subsection{Trimming and changes of coordinates}
A supporting row $w$ with tolerance $\beta_w>0$ is recorded
only when every assignment passed to its child satisfies
\begin{equation}\label{eq:score}
 \sum_{j:x_j\in Y_j} d_{wj}(x_j)\le B,\qquad
 d_{wj}(z)=\frac{\max_{a\in Y_j}wv_j(a)-wv_j(z)}{\beta_w}.
\end{equation}
All norms and inverse tolerances used here are at most fixed
powers of $\ell$. Keep each record in its own coordinates.
For later tests use the maximum over the surviving set, giving
the \emph{trimmed score}. Delete any option with any trimmed
score above $R$, one at a time until none remains. Deletion
cannot increase a surviving score. A singleton has zero score.
With one common threshold, for each record a sorted list with
a current maximum and a current minimum suffices. For each
menu, while any record has range above threshold, remove a
minimizer of its linear form and update all the lists. Fixed
tie rules make this deterministic.

The coordinate rules are those of \CM, Section 4.3.
We give details to distinguish linear changes from a lift.
\begin{enumerate}
\item For horizontal rows $v$ with widths $\beta_v$ set
$Q=\cB\cap\{x:|vx|\le\beta_v\text{ for all selected }v\}$
and $q=\operatorname{vol}(Q)/2^k$. Each $(v/\beta_v,0)$
is a bounded linear combination of at most two recorded
rows divided by their tolerances. Choose a maximum absolute
determinant basis among cube rows and the rows $v/\beta_v$.
Divide by a sufficiently large dimensional constant and use
these as the new coordinates. Cramer's rule bounds all omitted
row coefficients by one before division. Hence the inverse
image of the cube before division is between $Q$ and $kQ$.
The density multiplier due to coordinates is at most $C_k q$.
\item For a cost row $(g,-1)$ use tolerance a fixed multiple
of $\ell^{-J_c}$ and replace $C$ by
$(C-gX)/(C_k\ell^{-J_c})$. This multiplies $\rho$ by
$C_k\ell^{-J_c}$. In both cases the divisors ensure that
every surviving increment has magnitude at most $R$ in
each coordinate, by the trimmed scores.
\item If a restriction reduces rank, skip its rescaling.
Project onto coordinate rows giving a largest minor on
the surviving span. The projection is injective there,
with inverse bounded in fixed dimension. Keep the cost.
A pure deletion preserving rank changes no coordinates.
\item A lift appends $(Z'-\lambda X)/\omega$ for an
integer sum $Z'$, with $\omega=s^2\ell^{C_*}/B$. It has
increments bounded by one. The old coordinates remain.
\end{enumerate}
All linear changes preserve \eqref{eq:recovery}, as does a
lift by ignoring the last coordinate. The same recovery holds
back to any ancestor on surviving switches.

\begin{lemma}[One threshold]\label{le:loss}
On a path with $O(\ell)$ records and $O(B\ell^3)$ explicit
fixings, each preserved assignment has $O(B\ell^3)$ exceptional
labels. At most $O(B\ell/R)=o(B/s^2)$ of them still have a
nonsingleton regular set. Its surrogate incurs total trimmed
score $O(B\ell)$ in each old record.
\end{lemma}
\begin{proof}
Charge the first score deletion of an actual option to the
record causing it. At creation the option was regular and
its score was at least its trimmed score at deletion, hence
above $R$. Equation~\eqref{eq:score} pays for at most $B/R$
such labels per record. Explicit fixing leaves a singleton.
In an old record the still regular choices contribute at
most $B$. Each exceptional nonsingleton contributes at most
$R$, and singletons contribute zero. This proves the claim
even after changing all bases.
\end{proof}

An original coordinate is an initial axis retained up to
constant divisions. Other axes come either from recorded
rows or from a lift. On a recorded axis the sum of absolute
differences of the individual contributions of two surrogates
is $O(B\ell)$, by comparing both with the individual maxima.
This also holds for a rescaled cost by comparison with the
individual minima. For an added axis we will have $O(B)$
at creation. Subsequent changes occur only on labels that
are exceptional at the end of the path, and the original
increment bound on that axis was one. Thus $O(B\ell^3)$
suffices at all later nodes. For the initial cost use its
nonnegativity and the bound on actual costs proved below,
together with at most two units per exceptional label.

\subsection{The center of a dictionary node}\label{sec:center}
A dictionary node stores a center $o$. The surrogate of the
protected assignment, on its path, satisfies
\begin{equation}\label{eq:window}
                (X,C)\in o+B\ell^8\cB .
\end{equation}
In fact the estimates give $O(B\ell^3)$ in each coordinate.
Use the target in original axes and the center at introduction
in each added axis, applying the same divisions. These axes
are affected by at most one per exceptional label. For an
axis formed from supporting rows use the corresponding linear
combination of their current product maxima, in the coordinates
of those records. Recompute the maxima after deletions.
Lemma~\ref{le:loss} proves the assertion. For cost use the
current unconstrained minimum. Initially the protected actual
cost is at most two, and later the last cost record gives
the bound. Constants from translations are included in these
rules. For a supporting combination equal to a coordinate on
differences, for instance, take any common reference and add
to its coordinate the combination of the individual support
gaps at the reference. This gives the same center for every
reference.

We will use the following integral reference $a$ before
constructing reserves. The extra conditions in its construction
will also bound the cost of moving between predictions.

\begin{lemma}[Reference for the dictionary]\label{le:base}
At a dictionary node one can choose an integral reference $a$
whose vector lies within $B\ell^7$ of $o$ and that has total
trimmed score at most $B\ell^6$ for each record. It minimizes
the current cost at some horizontal price label by label.
An unsuccessful construction allows that branch to be discarded
without losing the protected path.
\end{lemma}
\begin{proof}
Over the fractional product require the current horizontal
coordinates to be within $B\ell^5$ of their centers.
On an edge that only restricts or linearly transforms the
parent, require also the old horizontal total in the old
coordinates to be within $BR\ell^{10}$ of the old center.
This is linear in the new horizontal total, by recovery.
For an addition the old axes are retained. The protected
surrogate is feasible. Indeed, relative to the parent it
changed only $O(B\ell^3)$ exceptional options, of old
increments at most $R$. The centers in the old constraints
are always taken before the edge.

Minimize the excess above the current product minimum in
cost plus the sum of all trimmed scores. For the protected
surrogate this quantity is $O(B\ell^3+B\ell^2)$. Discard if
infeasible or if the minimum exceeds $B\ell^4$. On surviving
switches each old cost is a positive multiple of the current
cost plus a horizontal linear form, and each old horizontal
coordinate is a horizontal linear form. Thus the objective
on differences is a positive multiple of $C$ plus a
horizontal linear form. Dual prices for the box constraints
show that every positive option minimizes $C$ at a common
horizontal price. A basic optimum has at most $k$ fractional
labels, since the extra constraints factor through $k$
coordinates. Round each to a support option. Each coordinate
and each trimmed score changes by at most $kR=o(B)$.
This proves the estimates. Computation of the reference and
the few fractional choices is given in Section~\ref{sec:generic}.
\end{proof}

\subsection{Protecting directions with small support loss}
\label{sec:guard}
For the sample take as base the surrogate of any one entry
before changing bases. Replacing all bases this way leaves
that entry's surrogate unchanged. For the dictionary take
Lemma~\ref{le:base}. Write $A_a$ for this reference vector.
For an admissible unit row put
\[
 f_j(w)=\max_{z\in Y_j} w(v_j(z)-v_j(a_j)),\qquad
 H(w)=\sum_j f_j(w)=h_K(w)-wA_a .
\]
All $f_j$ are nonnegative. The next operation is performed
once before the core test at a main node.

\begin{lemma}[Fixing for small losses]\label{le:guard}
Put $J=K_{\rm dep}+10$. One can fix $o(B)$ labels to their
bases so that, for the remaining product, simultaneously
for every admissible unit row,
\begin{equation}\label{eq:guard}
       H(w)\le B\ell^{40}\quad\Longrightarrow\quad
                   f_j(w)\le R/\ell^J\quad\text{for all }j .
\end{equation}
The work is a polylogarithmic number of support queries and
scans. After the operation the dictionary reference is still
within $O(B\ell^7)$ of its recomputed center if the coordinates
are unchanged.
\end{lemma}
\begin{proof}
Subdivide the facets of the admissible unit rows into closed
boxes of infinity diameter at most $1/(4(k+1)\ell^J)$.
There are polylogarithmically many. Repeatedly search the
unprocessed boxes for a row $w$ with current
$H(w)\le B\ell^{40}$. A support query separates the
epigraph of $H$, so this is a fixed-dimensional linear
optimization. For such a box, fix to their bases all labels
with $f_j(w)\ge R/(2\ell^J)$, then mark the box processed.
There are at most $2B\ell^{40+J}/R$ fixings per box.
Since $f_j$ is $(k+1)R$-Lipschitz in the infinity norm,
every remaining label has loss at most $R/\ell^J$
throughout that box. Further fixings can only decrease losses.
Reconsider unprocessed boxes after each step, since a
previously large minimum may have fallen. Stop when no
box qualifies. The total is $B\ell^{O(1)}/R=o(B)$.

The reference itself never changes. Its gaps to all old
support maxima and to the cost minimum can only decrease.
Use the individual record bound of Lemma~\ref{le:base}
for coordinates obtained by combinations. Original and
added centers are unchanged up to translations.
\end{proof}

If this operation lowers the rank, apply the projection and
restart at the new rank. If rank stays the same, use the
same bases and the same product for all occupied lattice
cosets, without another fixing pass. The reference entry
of a sample need not belong to each coset. The comparison
between it and any other entry will be made before the
coset split. This point matters because the loss in
\eqref{eq:guard} is measured at that particular reference.

\section{Reserves from one reference per menu}\label{sec:stars}

\subsection{Which switches to list}
If a label has $r$ options, its $r(r-1)$ ordered switches
can be too expensive. We list only switches from the current
base, called the star of that label. Use their negatives as
formal generators as well. Write $S$ for the union of the
stars with both signs and zero, always in the original integer
coordinates. Let $D$ contain zero and all actual switches,
with both orientations. For a finite set $U$ containing zero,
$tU$ denotes sums of at most $t$ members, allowing repetitions.
Set
\[
             m=|sS|,\qquad m_{\rm all}=|sD|.
\]
Only the second number is monotone under restriction and
replacement of the bases. Only the first need be calculated.

\begin{lemma}[Comparison independent of the bases]\label{le:star}
There is a constant $C=C(d,\alpha)$ such that
\[
 m\le m_{\rm all}\le |2sS|\le C m,\qquad
 m_{\rm all}\le\prod_{h=1}^d(1+2sW_h).
\]
\end{lemma}
\begin{proof}
A switch is a difference of two stars. The coordinate bound
is immediate. Here is a counting proof of the doubling estimate.
For each sum of at most $2s$ nonzero generators of $S$ take
a representation of minimum length, breaking ties by the
lexicographically least multiplicity vector in a fixed order.
The canonical vectors form a down-set. Replacing a subvector
by a shorter or lexicographically earlier one would improve
the whole representation.

There are at most $\prod_h(1+4sW_h)=s^{O_{d,\alpha}(1)}$
such vectors. If a vector has $t$ nonzero coordinates, its
subvectors give at least $2^t$ canonical vectors. Thus
$t=O(\log s)$. If $u$ coordinates are at least $\sqrt{s}$,
there are at least $s^{u/2}$ subvectors, so $u=O(1)$.
Replace every such large multiplicity $r$ by
$\ceil{r/4}$, leaving the smaller coordinates unchanged.
The new length is at most $s/2+O(\sqrt{s}\log s)<s$.
The new vector is canonical. To see the bounded multiplicity
of this map, any affected coordinate in the image is at
least $\sqrt{s}/4$, and only a bounded number of coordinates
can be this large by the same subvector count. Each has at
most five possible preimages. Thus every image has a bounded
number of preimages. This proves the claim.
\end{proof}

\subsection{Short relations and the few geometric inputs}
Make a formal rational vector for every generator of $S$,
identifying opposites and setting the zero vector to zero.
Factor out the span of all relations of length at most $2s$
whose signed original sum is zero. Let $u_b$ be the resulting
lift of $b$, $\Lambda$ the lattice generated by the lifts,
$r$ their rank and $\mathcal R=\conv\{u_b:b\in S\}$.
The projection to original columns is well defined and is
bijective on the $s$-fold sumsets. Consequently
$\binom{s+r}{r}\le m$ and $r=O_{d,\alpha}(1)$.
The invariant on short relations gives a linear map $F$
to the current horizontal space, with $F\Lambda=\Gamma$.
Use the lift of the star from $a_j$ to $z$ as the unique
lift of option $z$ at label $j$. Subtract the same base
contributions in all current coordinates. A difference of
two lifted options belongs to $2\mathcal R$, and the listed
generators are realized by actual differences. In particular
there is no need to introduce an option for each two-step route.

We prove the two estimates that let us use a single star per
label instead of a separate set of switches for each machine
pair as in~\cite[Section 5]{cm}. The only growth hypothesis is
the polynomial bound of Lemma~\ref{le:star}.

\begin{lemma}[Size in the lifted lattice]\label{le:tuple}
In the coordinates of a maximum determinant tuple of $r$
independent lifted stars, $\mathcal R\subseteq[-1,1]^r$.
The tuple generates a sublattice of index $O(m/s^r)$.
The index estimate also holds for any independent tuple
whose coordinates in this system have magnitude at most two.
\end{lemma}
\begin{proof}
Column replacement proves the coordinate bound. To bound
the index we show that $s\mathcal R\cap\Lambda$ has $O(m)$
points. We include the argument since the quotient uses
relations of total length at most $2s$.

Put $t=\lfloor s^{1/10}\rfloor$. Choose a maximal list of
stars with no nonzero relation having all integer coefficients
of magnitude at most $t$. Its size $j$ is bounded. Indeed
any fixed $j_0$ members give $(t+1)^{j_0}$ distinct sums
in $sS$ for large $s$, so $j_0$ cannot exceed a sufficiently
large constant by the polynomial bound on $m$.
Write every star as a rational combination of the list with
common denominator per star at most $t$ and numerators of
magnitude at most $t$. This follows by adjoining that star
and taking a relation. These relations have length at most
$(j+1)t\le 2s$, so they hold in the lift as well.
Use coordinate unit vectors for the list and choose opposite
coordinates for opposite stars. Let $A$ be these rational
columns, $L_0$ their integer span, and $P_0$ the linear map
sending the unit vectors to the lifted list.

The kernel of $P_0$ is spanned by the images in these
coordinates of the defining relations. Indeed substitution
of the rational expressions eliminates all other formal
generators by valid relations, leaving exactly those relations
on the list. Choose a basis from these images. Its members
belong to $L_0\cap 2s\conv A$. For $x\in s\mathcal R\cap\Lambda$
take preimages $v\in s\conv A$ and $w\in L_0$. Expand $w-v$
in this kernel basis and subtract the nearest integer multiples
from $w$. The new preimage belongs to $L_0\cap(1+j)s\conv A$.

By Carath\'eodory's theorem round down the coefficients of a
nonnegative representation on at most $j+1$ columns. The
remainder has one-norm $O_j(t)$ and belongs to $L_0$.
The quotient $L_0/\Z^j$ has order at most $(t!)^j$ and is
generated by $O_j(t\log(2t))$ columns, since each enlargement
at least doubles the order. Each column has order at most
$t$ modulo $\Z^j$. Represent the remainder modulo $\Z^j$
using $O_j(t^2\log(2t))$ columns, then use signed unit vectors
for an integer correction of norm $O_j(t^3\log(2t))=o(s)$.
Thus $x$ is a sum of $O(s)$ lifted stars. The canonical
down-set argument of Lemma~\ref{le:star} applies also to
these lifts. At each fixed multiple of $s$ their count is
polynomial in $s$, since one can split a sum into a bounded
number of sums of length $s$, each with at most $m$ values.
The same proof works down to scale $\sqrt{s}$ since the
polynomial bound persists. Iterating doubling a constant
number of times proves the desired $O(m)$ count.

Finally the tuple's half-open unit parallelepiped contains
one point per coset. In tuple coordinates $\mathcal R$
contains the unit one-norm ball. Adding nonnegative integer
vectors of one-norm at most $s-r$ therefore gives
$\Omega_r(s^r)$ distinct points per coset in $s\mathcal R$.
This proves the index bound. Changing the tuple multiplies
the determinant by at most $2^r r!$ under the stated condition.
\end{proof}

\begin{lemma}[Persistence after deleting labels]\label{le:persist}
Keep the bases on the surviving labels. Let $S'$ be the
surviving signed stars and zero, and $Z=\ell^G$. If
\begin{equation}\label{eq:size}
                         |sS'|\ge m/Z ,
\end{equation}
their lifts in the \emph{old} coordinates generate a subgroup
of index $O(Z)$ in $\Lambda$. For every linear functional $w$,
$\max_{b\in S'}|wu_b|\ge c h_{\mathcal R}(w)/Z$.
\end{lemma}
\begin{proof}
Write $A$ and $A'$ for the lifted stars, including zero.
The preserved equalities imply $|sA'|=|sS'|$. In the quotient
by the surviving subgroup, let $n$ be the number of cosets
reached by $sA$. Translating $sA'$ by one representative
per reached coset gives disjoint subsets of $2sA$, hence
$n\le C Z$. At each step until the quotient is exhausted
at least one new coset is reached, since the generators
are symmetric and include zero. As $s>CZ$ for large $p$,
all cosets have been reached.

Let $H=h_{\mathcal R}(w)>0$, $H'=\max_{a\in A'}|wa|$,
and choose $a_0\in A$ with $wa_0=H$. Translate $sA'$ by
$it_0a_0$ for $0\le i\le\lfloor s/t_0\rfloor$, with
$t_0=1+\lfloor 2sH'/H\rfloor$. The projected intervals
are disjoint, and the translates lie in $2sA$. Thus
$s/t_0\le CZ$, giving $H'/H\ge 1/(2CZ)-1/(2s)$.
The case $H=0$ is immediate. No support condition on the
original rows was used.
\end{proof}

\smallhead{Two facts used in assembling the reserve}
For a symmetric body spanned by its lattice points, enclose it
in a lattice basis box within a constant dilation. To see this,
use spanner coordinates scaled so the body contains the unit
ball and lies in a fixed-radius ball. A basis of maximum
volume from the body gives these inclusions by column
replacement. For effective construction one may use successive
orthogonal projections, taking a largest absolute projected
coordinate at each step. Each selected distance is within a
factor $\sqrt r$ of the maximum. Expansion in the orthogonal
frame bounds the ratio of the maximum volume to the selected
volume by $r!r^{r/2}$. Reduce the transformed lattice by
LLL~\cite{lll}. The product of each basis length and its dual
row norm is bounded in fixed rank by the orthogonality defect.
Round each dual support up. Since independent lattice vectors
belong to the body, each support is at least one, so rounding
at most doubles it. The resulting box is within a constant
dilation by the length bound. Its volume therefore has the
required determinant normalization.

We also need the following filling fact. In an integral
symmetric box $C$, let sets $Y_i$ contain zero, generate
the whole coordinate lattice and have density at least
$\theta$. Polynomially many sets in $1/\theta$ suffice
to contain a translate of $C\cap\Z^r$ in their sum.
For any one set every lattice vector in $2C$ has a
representation by $O_r(1/\theta)$ signed terms. Take a
shortest one, append the negative of the target and use
Steinitz~\cite{steinitz} after scaling the box to a cube.
Cyclically move the extra term to the end. The partial sums
remain in $4rC$. Translates of the set by every third
partial sum are disjoint, since an intersection would replace
at least three terms by two. Comparing volumes by counting
integer points proves the bound.

For some prefix sumset $Q$ and next set $Y$ we have
$|Q+Y|\le(1+\epsilon')|Q|$ with $\epsilon'=c_r\theta^2$
for a sufficiently small fixed $c_r>0$. Otherwise after
$i$ sets the lower bound $\theta(1+\epsilon')^{i-1}$ on the
size relative to the box would exceed $i^r$, already for
$i=O_r(\theta^{-3})$ with a sufficiently large constant.
By symmetry of translation loss and subadditivity,
$|(Q+v)\setminus Q|\le O_r(\epsilon'/\theta)|Q|$ for
every lattice $v\in2C$. Averaging over $x\in Q$ shows
that some $x+2C$ has fewer than $|Y|$ lattice points
missing from $Q$. For every lattice $u\in C$ one of the
points $x+u-Y$ therefore belongs to $Q$, as claimed.

\begin{lemma}[One family of reserves]\label{le:reserve}
Assume $k>0$. We can either fix $O(B\ell)$ labels so that
$m_{\rm all}$ falls by a factor at least $Z/C$, or obtain
a core whose stars generate a sublattice $\Lambda_*$ of
index $J_* = O(Z)$ in $\Lambda$. Put $\Gamma_*=F\Lambda_*$.
Its index in $\Gamma$ is at most $J_*$. The core has the
following disjoint collections.
\begin{enumerate}
\item There are $\ceil{B/s^2}$ reserves of at most
$s\ell^{O(1)}$ labels each. Each label supplies one actual
switch. For some $z$ depending on the reserve their lifted
subset sums contain
\[
             z+\bigl((4r+4J_*+4)\mathcal R\cap\Lambda_*\bigr).
\]
\item There are $\ceil{B/\ell}$ tuples of at most $r$ labels
each. In each tuple the designated switches satisfy
$\max|wu_b|\ge c' h_{\mathcal R}(w)/Z$ for every row $w$.
\end{enumerate}
\end{lemma}
\begin{proof}
Select labels provisionally, always removing \emph{every}
star of a selected label from future use in the attempt.
Test \eqref{eq:size} after each selection. On failure, fix
all labels removed so far to their bases. The resulting
$m_{\rm all}$ is at most $C|sS'|<Cm/Z$ by
Lemma~\ref{le:star} and $m\le m_{\rm all}$ before the step.
On a passed test compare the lattice of the remaining stars
with that at the start of the attempt. If it has decreased,
make the removals permanent for the core calculation and
restart. Each restart at least doubles the index, still
$O(Z)$ by \eqref{eq:size}. This permits $O(\log\ell)$
restarts. On success the core consists of the labels present
at the start of the last attempt. Earlier permanent removals
are excluded from the core only. They are still in the
regular product. Projection maps the quotient onto
$\Gamma/\Gamma_*$.

\smallhead{Tuples with distinct labels}
Use Euclidean coordinates on the lift. Repeatedly select an
available vector whose orthogonal distance from the span
already selected in this tuple is largest. Remove its whole
label. The passed test guarantees full span until $r$
vectors have been chosen. In Gram--Schmidt coordinates,
the absolute value of row $i$ of each later column and of
each final survivor is at most the $i$th pivot. Back
substitution expresses every final survivor in the tuple
with coefficients bounded by $2^r$. Thus, for any row,
the maximum on the tuple is at least $1/(r2^r)$ times the
maximum on the final survivors. Apply the support estimate
after \eqref{eq:size}. This argument allows several of the
originally largest vectors to come from the same label.

\smallhead{One batch for a reserve}
Start with no stars. Until their span has dimension $r$,
choose one available star outside the current span. Immediately
remove its entire label, test the size condition and check the
remaining lattice as above. If the attempt continues, the remaining
stars still span the lifted space. After reaching rank $r$, add
one available star outside the lattice generated by the selected
stars whenever that lattice is smaller than $\Lambda_*$. Use the
same deletion and tests after each selection. On a successful
attempt the available stars still generate $\Lambda_*$ at every
such step, so one of them must lie outside any proper sublattice.
This is why the construction never needs two switches on one label.
The tuple index estimate, or the determinant bound for
any independent tuple in the fixed box, bounds the initial
index by a polynomial in $p$. Each subsequent index drops
by a factor at least two. This needs $O(\ell)$ labels.
Use the actual orientation from the base. Let $D'$ be the
subset sums of the selected lifts. While $|D'|<m/(4Z)$,
at least $2|D'|$ distinct signed $s$-sums remain available.
Since $\sum_x |D'\cap(D'+x)|=|D'|^2$, some available
sum translates at least half the points out of $D'$.
The number lost under translation is symmetric and
subadditive, by the triangle inequality for symmetric
difference. One available star thus enlarges $D'$ by
at least $|D'|/(2s)$, in either orientation. Select its
label and continue. This takes $O(s\ell)$ labels.

\smallhead{Assembling a reserve}
Apply the lattice box statement to $\mathcal R$ in the
core lattice and dilate by a sufficiently large multiple of
$s\ell$. The box contains all batch sums. It has
$\ell^{O(1)}m$ or fewer lattice points by the index bound
in tuple coordinates, and every side parameter is at least
$s$. Each batch contains zero, generates the core lattice
and has density at least $\ell^{-O(1)}$. Thus the hypotheses
of the integer box sum lemma hold for large $p$.
Polylogarithmically many disjoint batches give a translated
box containing the required translate, since $J_*$ is
polylogarithmic. An attempt uses at most
\[
 O(B/\ell)+(1+B/s^2)s\ell^{O(1)}=O(B/\ell)
\]
labels. Including restarts gives the asserted removal bound.
The proof uses the existence of the translated box. The
algorithm need not find or store all its representations.
\end{proof}

\section{An extra coordinate or an integral improvement}
\label{sec:width}

Take the core of Lemma~\ref{le:reserve}. Let $\mathcal P$
be the sum of the convex hulls of the pairs consisting of
each lifted option and its current cost. Its projection by
$(y,c)\mapsto(Fy,c)$, with the upward cost ray added,
is $K$. At a point $v=(v_x,v_c)$ satisfying
\[
            v+\delta B\cB\subseteq K
              \qquad\text{(a deep point)}
\]
form the slice
\[
        S_v=\{y:Fy=v_x,\ (y,c)\in\mathcal P
                               \text{ for some }c\le v_c\}.
\]
It has full relative dimension in the indicated fiber. The
lifted projection spans because the option differences
generate $\Lambda$. The horizontal projection has $v_x$
in its interior, so it admits a lift in the relative interior
of that projection in lifted space. Mix a sufficiently small
fraction of this lift with a lift of cost at most $v_c-\delta B$
at $v_x$.

Put $\gamma=\ell^{-C_\gamma}$. The following proof gives the
width alternative directly for the rational slice used here.

\begin{lemma}[A common width test for the core]\label{le:slice}
Either every translate of $\gamma S_v$ in a parallel fibre
meets every translate there of $L_*=\Lambda_*\cap\ker F$,
or we obtain a row $\psi$ integral on $\Lambda$, nonzero on
$\ker F$, of width at most $\ell^{O(1)}$ on $S_v$.
\end{lemma}
\begin{proof}
Write $a=\dim\ker F$. If $a=0$ each fibre is one point.
Otherwise let $D_v=S_v-S_v$. Choose a basis $d_i$ of
maximum determinant in $D_v$, writing each as a difference
of two endpoints in $S_v$. Their $2a$ endpoints have mean
$z$. Interchanging one endpoint with its partner gives
$z\pm d_i/(2a)\in S_v$. Since every point of $D_v$ has
basis coordinates of magnitude at most one,
$z+D_v/(2a^2)\subseteq S_v$.

Transform $C=\gamma D_v/(2a^2)$ so that it contains the
unit ball and lies in a ball of radius depending only on
$a$, as in Section~\ref{sec:stars}. Reduce the transformed
lattice $L_*$ by LLL. If all basis lengths are at most
$1/a$, rounding the coordinates of any vector leaves error
of Euclidean norm at most $1/2$. Thus every translate of
$C$ meets every translated lattice, which proves the first
outcome by the inclusion above.

Otherwise the dual form of a longer basis vector has bounded
norm by the orthogonality defect. Its pullback is integral on
$L_*$ and has support $O_a(1/\gamma)$ on $D_v$. Now
$[\Lambda\cap\ker F:L_*]\le J_*$ by injection into the
quotient by $\Lambda_*$. Multiply the row by this kernel
index. It is integral on $\Lambda\cap\ker F$, a saturated
sublattice of $\Lambda$ because $F$ is linear. Extend a
basis of that sublattice to a lattice basis by Smith normal
form and put zero on the additional basis vectors.
The resulting width is $O_a(J_*/\gamma)=\ell^{O(1)}$.
Only the difference body, the core lattice and the rational
support queries of Section~\ref{sec:time} enter the test.
\end{proof}
Call the first outcome wide and the second narrow, and
denote the width upper bound by $\kappa$.

\begin{figure}[ht]
\centering\small\setlength{\unitlength}{1mm}
\begin{picture}(145,35)
\multiput(9,8)(0,7){4}{\multiput(0,0)(8,0){7}{\circle*{1}}}
\multiput(86,8)(0,7){4}{\multiput(0,0)(8,0){7}{\circle*{1}}}
\color{teal}\linethickness{0.45mm}
\put(33,18){\oval(39,23)}
\put(110,18.5){\oval(43,4)}
\color{ink}
\put(33,0){\makebox(0,4){Wide slice}}
\put(110,0){\makebox(0,4){Narrow slice}}
\put(136,16.5){\vector(0,1){4}}
\put(138,18){\makebox(0,0)[l]{$\psi$}}
\end{picture}
\caption{A two-dimensional fibre in lattice coordinates.
On the left, rounding reaches the translated lattice. On
the right, a short dual direction gives an extra row. The
test uses all translations, even when the displayed slice
already contains a lattice point.}
\end{figure}
\smallhead{Freedom provided by the tuples}
Put $h=\floor{\delta B/(100(r+1)R)}$. Even after avoiding
the exceptional nonsingletons of any one assignment there
are $h$ available tuples, since $h=o(B/\ell)$ and
Lemma~\ref{le:loss} excludes $o(B/s^2)$ labels. Fix all
their designated segments to the midpoints. The projected
support decreases by at most $rhR\le\delta B/100$ for
rows of one-norm one. Varying the segments about the
midpoints then provides all lifted displacements in
$(c_1h/Z)\mathcal R$ with cost change at most $rhR$.
Indeed the support of the symmetric sum of these segments
in direction $w$ is half the sum of the absolute scalar
products with their switches. Each tuple contributes at
least $c'h_{\mathcal R}(w)/(2Z)$ by Lemma~\ref{le:reserve}.

\subsection{Narrow slices}\label{sec:narrow}
By LP duality there are affine lower and upper bounds on
$\psi y$ throughout $\mathcal P$,
\[
 \lambda Fy-\xi c+\beta\le\psi y
               \le\lambda'Fy+\xi' c+\beta',\qquad \xi,\xi'\ge0 ,
\]
equal to the respective slice extrema when the bounds are
evaluated at $v$. Define
\[
 f_1(y,c)=\psi y-\lambda Fy+\xi c,\qquad
 g(x,c)=(\lambda'-\lambda)x+(\xi+\xi')c+\beta'-\beta .
\]
Then $0\le f_1-\beta\le g(Fy,c)$, $g\ge0$ on $K$ and
$g(v)\le\kappa$. Evaluating at the minimizing corner of
the cube about $v$ gives
\begin{equation}\label{eq:slope}
       \|\lambda'-\lambda\|_1+\xi+\xi'\le\kappa/(\delta B).
\end{equation}
With tuple midpoints fixed there is still a lift at $v_x$
of cost at most $v_c-\delta B/2$. Vary the tuples as above.
The horizontal displacement and cost increase are at most
$rhR$. Since $g$ is nondecreasing in cost, $0\le f_1-\beta
\le 2\kappa$ throughout these variations. Subtracting $\xi c$
adds oscillation at most $2\xi rhR$. It follows that
\begin{equation}\label{eq:approx}
 h_{\mathcal R}(\psi-\lambda F)
       \le O(\kappa Z/h)\le s^2\ell^{O(1)}/B=o(1/s).
\end{equation}

Take the integer value $\psi u_b$ on each star option as
the raw coordinate $Z'$. An arbitrary switch, including one
between two nonbase choices, is a difference of two stars.
Its raw increment is within twice \eqref{eq:approx} of
$\lambda$ on its old horizontal increment. It is the nearest
integer to that number. Thus it depends only on the original
switch. In a signed relation of length at most $2s$ the
horizontal part cancels, leaving an integer of absolute
value at most $4s\,h_{\mathcal R}(\psi-\lambda F)<1$.
This proves the full relation invariant even if the next
node chooses different stars. The rank increases because
$\psi$ is nonzero on $\ker F$ and the star options span
the lift.

For any family of surrogates with joint vectors $A_i$ satisfying
$g(A_i)\le\ell^{O(1)}$, the sum of absolute differences
in their individual $f_1$ contributions is polylogarithmic.
Indeed the sum of the label minima is at least $\beta$.
The sum of absolute differences on $C$ is $O(B\ell^3)$
in the applications. By \eqref{eq:slope} the same
polylogarithmic estimate applies to $Z'-\lambda X$.
With $\omega=s^2\ell^{C_*}/B$, choosing $C_*$ large
enough therefore bounds each normalized increment by one
and this sum of absolute differences by $B/20$.
For a dictionary point within $\delta B/(100(k+1))$
of $v$ we have $g(A_i)\le2\kappa$ and
$Z'-\lambda X=\beta-\xi v_c+O(\ell^{O(1)})$.
Use $(\beta-\xi v_c)/\omega$ as the new center.
This proves the promised accuracy at introduction.

\subsection{Wide slices}\label{sec:wide}

The key issue is the support removed when exceptional labels
are prescribed. Their \emph{total diameter} may be of order
$B\ell$, larger than the depth $\delta B$. A bound on the
loss at their bases suffices.

\begin{lemma}[Transfer after directional fixing]\label{le:wide}
Suppose \eqref{eq:guard} holds at the current product. Let
$y_0$ be the lift of a source surrogate, with its exceptional
choices at the common bases. In the wide case put
\[
 a_w=(h_K(w)-wv)/B,\qquad
 t=(\tau-\gamma v)/(1-\gamma).
\]
Assume $\tau_x-Fy_0\in\Gamma_*$ and, for every admissible
unit row $w$,
\begin{equation}\label{eq:widemargin}
 h_K(w)-wt\ \ge\ \tfrac12 Ba_w,\qquad
               H(w)/B\le 4a_w+\ell^{30}.
\end{equation}
There is a regular integral assignment fixing the source's
exceptional labels to their bases with horizontal sum
$\tau_x$ and cost strictly below $\tau_c$.
\end{lemma}
\begin{proof}
\smallhead{Step 1. Prescribing the exceptional labels}
Always $a_w\ge\delta\|w\|_1$. If $H(w)\le B\ell^{40}$,
the loss in support on prescribing the exceptional labels
is at most
\[
           O(B\ell/R)\,R/\ell^J=o(\delta B)
\]
by Lemmas~\ref{le:loss} and~\ref{le:guard}. Otherwise it
is at most $O_k(B\ell)$, whereas
$a_w\ge(\ell^{40}-\ell^{30})/4$.
In both cases the loss is $o(Ba_w)$ uniformly. This is
the reason for separating directions according to $H$.

\smallhead{Step 2. Reserving labels}
Choose a reserve avoiding the exceptional nonsingletons.
It exists by disjointness and Lemma~\ref{le:loss}. Fix its
initial choices and translate the lift by its $z$ without
changing costs. Denote the resulting fractional product,
with the prescriptions, by $\mathcal P'$. Since $z$ is
attainable by the reserve, the additional change of projected
support is at most $O_k(Rs\ell^{O(1)})=o(\delta B)$.
By \eqref{eq:widemargin} the projected epigraph contains
$t+(\delta B/3)\cB$. Fix the tuple midpoints avoiding the
prescriptions. The preceding variation argument gives a
lift $y$ with $Fy=t_x$ such that
\[
 y+(c_1h/Z)\mathcal R\subseteq
 \{u:(u,c)\in\mathcal P'\text{ for some }c\le t_c-\delta B/6\}.
\]

\smallhead{Step 3. Paying for the cost perturbation}
For each $u\in S_v$, take a realization at cost at most
$v_c$. After the prescriptions, initial reserve choices and
translation by $z$, it has lift $u+e$ with
$e\in D_1\mathcal R$, $D_1=O(B/s^2)$.
This follows from the count of nonsingleton exceptions and
the reserve size, since an option difference lies in
$2\mathcal R$. Its cost is at most $v_c+O(B\ell)$.
Choose $C_\gamma$ so large that
\[
 \gamma D_1\le(1-\gamma)c_1h/Z,\qquad
                     \gamma B\ell=o(\delta B).
\]
This is possible because $R/s^2$ is polylogarithmic.
Mix $u+e$ in proportion $\gamma$ with
$y-\gamma e/(1-\gamma)$ in proportion $1-\gamma$.
The errors cancel. Every point of
$\gamma S_v+(1-\gamma)y$ lies above $\tau_x$ in
$\mathcal P'$ at cost at most $\tau_c-\delta B/10$.
The large cost perturbation has been multiplied by
$\gamma$ before using the cost margin.

\smallhead{Step 4. Correcting a rounded point}
The coset $y_0+\Lambda_*$ meets the fiber over $\tau_x$
in a translate of $\Lambda_*\cap\ker F$ by hypothesis.
Width gives a point $u'$ of that coset in the mixed slice.
Remove the translation and minimize cost at lift $u'-z$
with the prescribed and reserve choices fixed. At most $r$
labels are fractional in a basic optimum. Round them to
support options. Relative to $y_0$, the residue modulo
$\Lambda_*$ of the rounded solution is a sum of differences
on free labels. Prescribed choices agree, and all reserve
switches lie in $\Lambda_*$. A sublist of at most $J_*-1$
free differences realizes that residue. To see this, delete
an intervening zero sum whenever two residue prefixes
coincide. Restore those sublist labels to their source choices.

The remaining error from $u'-z$ belongs to $\Lambda_*$
and lies in $(4r+4J_*)\mathcal R$. The reserve supplies
$z$ plus the correction by Lemma~\ref{le:reserve}.
The additional cost is bounded by
$(r+J_*+s\ell^{O(1)})R=o(\delta B)$.
Hence the resulting assignment has the asserted strict
improvement.
\end{proof}

\section{Predicting and pruning}\label{sec:prune}

We describe the recursion in detail. It is important to
keep the key of an actual assignment separate from its
surrogate. The projected cover applied below is the part
of the argument we import from \CM\ without reproducing
its convex geometric proof.

\subsection{The projected cover}
\smallhead{External lemma and its precise role}
The next statement is the geometric input in
Theorem~\ref{th:goal}. For the dictionary the pair condition
is checked after a change of origin. For pruning it must
survive the use of surrogate keys. In each application check
the diagonal pair $i=j$ as well, since then the right hand
side in \eqref{eq:cover2} reduces to $\eta$.

We use \CM, Lemma 6.1, with $a=12$. Each member $i$ of
a finite list has a point $y_i$ of norm at most $\ell^a$
and a key $t_i$ whose horizontal norm is at most $\ell^a$.
The scalar component of $t_i$ has no bound. Here norms
are infinity norms. The nonnegative continuous homogeneous
losses $G_i$ on admissible rows must satisfy, for a common
function $H_0'$ and all admissible unit rows,
\begin{align}
 |G_i(w)-H_0'(w)+wy_i|&\le \eta(1+G_i(w)),&
 G_i(0,-1)&\le\ell^a,\label{eq:cover1}\\
 \text{for each ordered pair }i,j\quad
 G_i(w)&\le w(t_j-t_i)+\eta
          &&\text{for some such }w.\label{eq:cover2}
\end{align}
Here $\eta=\ell^{-C_{\rm cov}}$ is sufficiently small
for given $k,a,D,J_c$. The cover classifies a fixed fraction
of the list. Repeating on the unclassified sublist gives at
most $\ell^{(a+2)k+D+1+o(1)}$ classes on a polynomial list.
There are two types.
\begin{itemize}
\item A cost class has a row $(g,-1)$ with polylogarithmic
norm and losses at most $\ell^{-J_c}$.
\item A horizontal class has at most $k$ rows $v$ with
widths $\beta_v$, bounded above and below by fixed powers
of $\ell$, with
\[
 |v(t_i^x-t_j^x)|,\ |v(y_i^x-y_j^x)|\le\beta_v,\qquad
                  q\le C_{k,D}\ell^{6k-D}.
\]
Here the superscript $x$ means horizontal part. Each
$(v/\beta_v,0)$ is a bounded difference of at most two
admissible supporting rows normalized by their loss tolerances.
Each such loss is at most its tolerance on the class.
\end{itemize}
Use the supporting rows to record \eqref{eq:score}, allowing
a fixed factor of slack. The cover uses polylogarithmically
many common support optimizations and polylogarithmic work
per member. In each application its losses are support
functions minus linear forms, as required by that assertion.
The exponents for the stored rows and tolerances are fixed
before $K_{\rm dep}$ is chosen.

\subsection{The dictionary recursion}
Stop at rank zero or when cost differences are linear
in the horizontal differences. At such a node output the
integral reference of Lemma~\ref{le:base}. We will show
that in the second case at most $T_0=o(B_0)$ labels have a choice.
At every other node do the directional fixing of
Lemma~\ref{le:guard}. If rank falls, start the next node
using the projection rule. If the rank stays the same
and the cost becomes dependent, stop with the retained
reference. Otherwise keep the reference and apply Lemma~\ref{le:reserve}. A
size decrease gives a single child with the specified labels
fixed. Otherwise proceed as follows.

Cover \eqref{eq:window} by a grid of mesh at most
$\delta B/(100(k+1))$ including its boundary. Retain the
points in $K'=K+(\delta B/4)\cB$. The point nearest to
the protected surrogate $A$ is retained. At each deep
point $v$ use the width alternative. A narrow point gives
one child with the additional coordinate of
Section~\ref{sec:narrow}. A wide point can be discarded.
Indeed if $\|A-v\|_\infty$ is within the mesh, take
$\tau=(A^x,A^c-\delta B/10)$. The displacement
$\tau_x-A^x=0$ satisfies the lattice condition. The
evaluation of $(\tau-v)/(1-\gamma)$ has magnitude at
most $\delta B\|w\|_1/4$. The reference and $v$ are both
within $O(B\ell^8)$ of the center after the directional
fixing, so $H(w)/B\le a_w+O_k(\ell^8)$.
Lemma~\ref{le:wide} gives a cheaper regular assignment.
Restore the actual choices at the exceptional labels.
By \eqref{eq:recovery} this strictly improves $x^*$ at the
same original weight, a contradiction.

For the other retained points $v_i$ put
\[
 y_i=t_i=(v_i-o)/B,\qquad
          G_i(w)=(h_{K'}(w)-wv_i)/B .
\]
Equation~\eqref{eq:cover1} holds with equality in its first
comparison at zero error, taking
$H_0'(w)=(h_{K'}(w)-wo)/B$. The cost bound follows from
the product minimum and the window. Failure of depth at
$v_j$ gives a unit row with $G_j(w)=O_k(\delta)$ by
separation. Then $G_i(w)=G_j(w)+w(t_j-t_i)$, proving
\eqref{eq:cover2}. Apply the cover. For every class make
one child with its recorded rows, trimming and coordinate
change. The grid error adds $O_k(\delta)$ to the normalized
loss in any unit direction, and passing from $K'$ to $K$
does not increase it. By the choice of $K_{\rm dep}$ a
constant factor increase in each tolerance suffices for
\eqref{eq:score}. Nonnegativity lets us use just the
regular part of the surrogate's loss in that equation.

On the protected path the terminal reference differs from
$x^*$ on at most $O(B_0\ell^3)+T_0$ labels. Set
\[
       H_0=B_0\ell^6,\qquad H_2=\ceil{p^{b_1/3}}.
\]
Keep only complete predictions with normalized original
weight within $H_0$ in every row of the target, initial
cost at most $2+2H_0$ and at most $K_1+H_0$ changes from
the original baseline. The path prediction passes all three
tests. The resulting dictionary $\cD$ is fixed before partitioning the labels.
Section~\ref{sec:size} bounds its cardinality. A branch
with more than $K_1+B_0\ell^5$ missing original baselines
can be discarded at once by Lemma~\ref{le:loss}.

\section{Keys and surrogates in pruning}\label{sec:keys}
At a node of the partition tree start afresh with the whole reduced
menu of each sampled label. Set $B=B_1$. We distinguish this
sample from a node in the geometric recursion on it. During
the recursion the label set stays fixed, even if a choice
becomes a singleton. At rank zero or cost dependence retain
the entries and stop. At each geometric node let
$A_i$ be the current joint surrogate vector for entry $i$,
and let $(\chi_i,c_i)$ be its key. Initially use the actual
horizontal and initial cost sums of the entry. Maintain
\eqref{eq:recovery} for differences of keys with the actual
original differences on the left. Initially $\chi_i$ lie
in one translate of $\Gamma$. After a restriction partition
by cosets of the surviving lattice in the old coordinates,
then apply the same linear transformation to key differences
as to surviving switches. The differences in a coset are
in the surviving span. A common translation is immaterial.

Let $O_i$ agree with $\chi_i$ on the retained original
axes and be zero on every other axis, including cost.
With any common reference $i_0$ in the class set
\[
 t_i=((\chi_i,c_i)-(\chi_{i_0},c_{i_0})-O_i+O_{i_0})/B,\qquad
 y_i=(A_i-A_{i_0}-O_i+O_{i_0})/B .
\]
We maintain
\begin{equation}\label{eq:diam}
 \|\chi_i-\chi_j-O_i^x+O_j^x\|_\infty\le B,\qquad
 \|A_i-A_j-O_i+O_j\|_\infty\le B\ell^8 .
\end{equation}
The first bound holds initially and is verified for each
new axis below. The second follows on original axes from
the exception count, and on other axes from the individual
absolute differences after Lemma~\ref{le:loss}.

\begin{lemma}[Support comparison]\label{le:comparison}
Write $G_i(w)=(h_K(w)-wA_i)/B$. For every fixed $c'>0$,
at each comparison satisfying \eqref{eq:diam}, uniformly
on admissible unit rows,
\begin{equation}\label{eq:omit}
  G_j(w)\le2G_i(w)+\ell^{10},\qquad
  |w(O_i-O_j)|/B\le\ell^{-c'}(1+G_i(w)).
\end{equation}
\end{lemma}
\begin{proof}
Apply \eqref{eq:sampling} on the original axes with their
scalar divisions. Replacing actual choices by surrogates
in the absolute sum costs $O_k(B\ell^3)$, and including
the other components there costs at most another
$O_k(B\ell^3)$. For the full row the sum of absolute
differences of the surrogate contributions is at most
$B(G_i(w)+G_j(w))$, by comparison with the individual
maxima. Thus
\[
 |w(O_i-O_j)|/B\le C_k\lambda_s(G_i+G_j+O_k(\ell^3))
           +p^{b_1/3}\ell^{O_{d,\Delta}(1)}/B .
\]
By \eqref{eq:diam}, $|G_i-G_j|$ is bounded by
$(k+1)\ell^8+|w(O_i-O_j)|/B$. The two coefficients
$\lambda_s$ and $p^{b_1/3}\ell^{O_{d,\Delta}(1)}/B$ decrease
polynomially in $p$. Absorb the $G_j$ term to obtain
the first claim and substitute it back to obtain the second.
\end{proof}

\subsection{Deleting a group of targets}\label{sec:groups}
Use the same terminal rules, directional fixing and core test
as in the dictionary, splitting by cosets after deletions.
The comparison of Lemma~\ref{le:comparison} holds immediately
after fixing and before splitting, including for the entry
chosen as the base. On a size decrease recurse immediately.
Otherwise partition by $\chi_i$ modulo $\Gamma_*$, calling
each class a color. Keep the pre-split base assignment $a$ throughout this operation.
For the algebra below take $i_0$ to be the entry defining $a$,
even in colors that do not contain it. Its surrogate still equals
$a$ after directional fixing. All entries shared the diameter and
support estimates with this origin before splitting. Subtracting
one common origin does not change any pairwise key difference.
Only the two entries of a proposed transfer must share a color.
Thus we need no new directional fixing and no assumption that
the base lies in every coset.

Within a color a transfer from $i$ to $j$
requests the vector
\begin{equation}\label{eq:tau}
   \tau^0=A_i+(\chi_j-\chi_i,c_j-c_i)
    =A_{i_0}+B(y_i-t_i+t_j)+O_j-O_{i_0}.
\end{equation}
A strictly cheaper regular assignment at this horizontal
vector that agrees with the source at exceptional labels
allows deletion of $j$. Restore the actual exceptional
choices of $i$. Identity~\eqref{eq:recovery} on switches
and key differences then gives exactly the original weight
of $j$ at a strictly smaller initial cost.

Partition the source vectors $y_i^x-t_i^x$ and target
vectors $t_j^x$ separately into cells of mesh at most
$\delta/(1000(k+1))$. There are polylogarithmically many
cell pairs by \eqref{eq:diam}. For each pair let $b'$ be
the sum of the two cell representatives and choose a source
$i_*$ maximizing $y_i^c-t_i^c$ in the source cell.
For the sorted target values $z=t_j^c$ test
\[
      v(z)=A_{i_0}+B\bigl(b',y_{i_*}^c-t_{i_*}^c+z\bigr)
\]
for depth. By upward closure the first successful value
is found by binary search. Apply the width alternative
there. If any pair has a narrow outcome, add one coordinate
for the whole color as proved below, making no deletions in
that color. Otherwise delete all targets at or above the
first successful value for each successful pair.

\smallhead{Justifying wide deletions}
Use the first successful $v$ and source $i_*$. For each
indicated target take $\tau=(\tau_x^0,v_c-\delta B/10)$.
Then $\tau_c^0\ge v_c$, and the lattice condition holds
by color. For $a_w$ of Lemma~\ref{le:wide},
\[
                 G_{i_0}(w)\le a_w+O_k(\ell^8).
\]
Indeed the horizontal displacement is $O_k(B\ell^8)$,
$v_c$ is at least the product minimum and the cost of
$A_{i_0}$ exceeds that minimum by $O(B\ell^3)$.
Apply \eqref{eq:omit} to the entry used as the base
before the split. Its surrogate is still that base,
so $H(w)/B\le 2G_{i_0}(w)+\ell^{10}$.
Apply the second part of \eqref{eq:omit} within the
color with $c'$ sufficiently large. It gives
$|w(O_j-O_{i_0})|/B=o(a_w)$, since $a_w\ge\delta$.
The horizontal grid error is at most
$\delta B/(100(k+1))$. Together with the cost change,
$w(\tau-v)\le Ba_w/4$. Since $\gamma=o(1)$ this proves
both conditions of \eqref{eq:widemargin}, so the transfer
is valid. Its source may itself subsequently be deleted.

\smallhead{Justifying a lift for the entire color}
For a narrow $v$, \eqref{eq:slope} and the preceding
horizontal and cost estimates give $g(A_{i_0})\le\ell^{O(1)}$.
If $g$ is nonconstant, put $w=-\nabla g/\|\nabla g\|_\infty$.
Since $\min_K g\ge0$, \eqref{eq:omit} gives
\[
 g(A_i)\le 3g(A_{i_0})+B\|\nabla g\|_\infty\ell^{10}
                \le 3g(A_{i_0})+\kappa\ell^{10}/\delta .
\]
For constant $g$ this bound holds directly. Thus
Section~\ref{sec:narrow} applies to the whole color.
Before normalization append to $\chi_i$ the integer
\[
            Z'(\bar x_i)+
          \left\lfloor\lambda(\chi_i-A_i^x)\right\rceil ,
\]
where the last symbol means nearest integer with a fixed
tie rule. Partition by cosets of the extended lattice
in $\Gamma\times\Z$ and apply the normalization.
The new key component is the surrogate component plus
an error of magnitude at most $1/(2\omega)$. This is
$o(B)$, and the surrogate diameter is at most $B/20$.
Both bounds in \eqref{eq:diam} follow. Ignoring the last
component recovers the old differences.

\smallhead{Classifying the remaining entries}
If no lift was taken, apply the projected cover to the
survivors of the color. Equation~\eqref{eq:cover1}
holds by \eqref{eq:omit} with $H_0'=G_{i_0}$ and
\eqref{eq:diam}. For a remaining ordered pair the depth
test at $v(t_j^c)$ has failed. A separating unit row gives
loss there below $\delta B\|w\|_1$. Replacing the maximizing
source by $i$ can only decrease the tested cost. Accounting
for grid errors yields
\[
  G_i(w)\le w(t_j-t_i)+O_k(\delta)+w(O_{i_0}-O_i)/B .
\]
If $t_j^c-t_i^c<-\ell^a$, use $(0,-1)$ directly in
\eqref{eq:cover2}. Otherwise $w(t_j-t_i)$ is bounded
above by $O_k(\ell^a)$, even for arbitrarily large positive
cost differences. First absorb the last term by
\eqref{eq:omit}, then use the resulting $G_i(w)=O_k(\ell^a)$
in that estimate with a larger $c'$. This gives
\eqref{eq:cover2}.

In each class the support loss pays for \eqref{eq:score}.
For a new horizontal axis the cover bounds the key diameter
after subtracting original contributions. Its two supporting
rows have only polylogarithmic normalized losses and
multipliers. Equation~\eqref{eq:omit} restores the omitted
part at cost $o(B)$ even with those factors. The fixed
dimensional divisor gives the first inequality of
\eqref{eq:diam}. The second follows again from
Lemma~\ref{le:loss}. Cost changes leave horizontal keys
unchanged. This completes the induction. Every entry
continues in at most one child.

\section{Counting all nodes and all retained states}\label{sec:size}

We give the accounting since a bound for one path would
be insufficient. The underlying potential is that of \CM,
Section 8. Here the monotone quantity is $m_{\rm all}$,
even though we construct the reserves using $S$.

\subsection{Density and cosets}
There are $k$ independent switches in the cube of radius
$R$. Their parallelepiped gives covering radius at most
$kR$ and $\Vol\ge c_k R^{-k}$.
Comparing translates of nearest point cells with the
enlarged and contracted cubes gives
$\Theta_k(B^k\Vol)$ points of $\Gamma$ in any cube of
radius $B$, since $R=o(B)$. It gives upper bounds
$O_k(R^k\Vol)$ and $O_k((sR)^k\Vol)$ for radii $R$ and
$sR$. The latter bounds $m_{\rm all}$ by recovery of
original sums. At rank zero all these counts are one.

At unchanged rank let $I$ be the index of the surviving
lattice before rescaling. At most $I$ cosets occur and
\begin{equation}\label{eq:index}
           \Vol'/\Vol\le C_k q/I .
\end{equation}
For a pure deletion or cost change use $q=C_k=1$ in this
formula. No coset partition is needed in the dictionary.
For an addition let $I_+$ be the index of the extended
lattice in $\Gamma\times\Z$ before normalization. It is
finite by the rank increase. At most $I_+$ cosets occur and
\[
           \Vol'/\Vol\le C_k s^2\ell^{C_*}/(B I_+) .
\]
This follows by multiplying the fundamental volume by
$I_+$ and then by $1/\omega$.

Suppose the rank drops from $k$ to $l$. Denote the
surviving lattice before projection by $\Gamma'$ and
its span by $E$. Projection through a largest minor
distorts volume on $E$ by a dimensional factor. Then
\begin{equation}\label{eq:drop}
  \Vol'\le C_k R^{k-l}\Vol,\qquad
  \#\{\text{occupied cosets}\}\le C_k B^{k-l}\Vol/\Vol' .
\end{equation}
For the first inequality complete a basis of $\Gamma'$ by
$k-l$ old switches to a full-rank sublattice of $\Gamma$.
For the second, take a unit horizontal row annihilating
$E$. For any two entries before restriction, the difference
of their label contributions is annihilated wherever both
surrogate choices survive. Else at least one entry is
exceptional before or after restriction. On original axes
there are $O(B\ell^3)$ such contributions of bounded size.
On the other axes the total absolute difference is already
$O_k(B\ell^3)$. Therefore the absolute sum of the scalar
original contributions is $O_k(B\ell^3)$, including the
cancellation against the other axes on surviving labels.
Equation~\eqref{eq:sampling} bounds the omitted signed
original contribution by $o(B)$. By \eqref{eq:diam} the
key diameter perpendicular to $E$ is $O_k(B)$. Choose a
representative of each occupied coset with component along
$E$ of norm $O_k(R)$ after a common translation, using
the covering radius in $E$. Translating the
$\Omega_k(B^l\Vol')$ points in a radius $B$ cube of
$\Gamma'$ by these representatives yields disjoint sets
in one old cube of radius $O_k(B)$. Counting gives
\eqref{eq:drop}. For a dictionary child the first inequality
and $R=o(B)$ suffice.

\subsection{Termination and numerical depth}
Provisionally stop at $\ceil{k_*/2}$ additions or a large
constant times $\ell$ main steps. We show these caps are
not reached along any continuing path. Each main
step records a bounded number of rows and fixes at most
$O(B\ell)$ labels including the directional fixing.
Consequently the loss estimates used so far apply up to
the caps. A fixing pass that reduces rank counts as a
rank drop. Otherwise there is at most one such auxiliary
pass per main step. Its cosets have the same regular product
at that point.

There are $O(\ell/\log\ell)$ size decreases by
Lemma~\ref{le:star} and Lemma~\ref{le:reserve}. Horizontal
restrictions at unchanged rank at least halve the density
for sufficiently large $D$. With $u$ additions there can be
at most $d+u$ units of rank loss. By the density estimates,
$R\le p^{3\alpha}$ and $B=\ceil{p^\beta}$, where
$\beta=b_0$ or $b_1$, we obtain
\[
 -3\alpha k-o(1)\le\log_p\Vol
 \le d+o(1)+3\alpha(d+u)-(\beta-2\alpha)u .
\]
Here the polylogarithmic factors on rank changes occur
only a bounded number of times under the cap. Since
$k\le d+u$, this implies
$(\beta-8\alpha)u\le d(1+6\alpha)+o(1)$.
Thus $u\le2(d+1)/b_0<\ceil{k_*/2}$. In particular
\begin{equation}\label{eq:rankcap}
 k\le k_*,\qquad \Vol\le p^{d+1},\qquad
                     (C_kR)^k\le p .
\end{equation}
Counting factors of two in the same inequality bounds
the horizontal restrictions by $O(\ell)$.

Take $D_0$ with the common denominator of \eqref{eq:fine}
at most $p^{D_0}$. Its choice is justified in the next
subsection independently of all logarithmic exponents.
While the joint switches have rank $k+1$, their lattice
has density $\widehat{\Vol}$ satisfying
\[
        c_k R^{-(k+1)}
             \le\widehat{\Vol}\le 2p^{D_0}\rho\Vol.
\]
Indeed the projection to $\Gamma$ has vertical kernel
of step $h_\perp>0$. By \eqref{eq:recovery}, $\rho h_\perp$
is a positive multiple of the reciprocal of the initial
denominator. Also $\widehat{\Vol}=2\Vol/h_\perp$.
This bounds $\rho$ below by $p^{-(D_0+d+4)}$ while
independent. Each horizontal-rank-preserving cost rescaling
multiplies $\rho$ by $C_k\ell^{-J_c}$. Including a possible
last rescaling giving dependence there are $O(\ell/\log\ell)$
of them, and $\rho\ge p^{-D_1'}$ for $D_1'=2(D_0+d+6)$.
A cost restriction dropping rank was counted separately.
This proves the path bounds with constants independent
of the provisional step cap. In particular there are
$O(B\ell^2)$ explicit fixings.

\subsection{Perturbations for all prices}\label{sec:generic}

\begin{lemma}[Few ties at every price]\label{le:ties}
At every horizontal price, in every regular product, the
minimizing options have at most
$T_0=O_{d,h_0}(p^{d/h_0})=o(B_0)$ options in excess
of one per label. In particular, if the current cost
is linear on the horizontal switches, at most $T_0$
labels have a choice.
\end{lemma}
\begin{proof}
At every label take one minimizing option as a temporary
origin. Take the switches from it to all its other
minimizers, of total number $t$. If $t<h_0$ the assertion
is immediate. Otherwise consider every $h_0$-element
subset of this list. Two such subsets of equal total
original displacement give equal sums of current increments
by the short-relation invariant, since $h_0\le s$ for
large $p$. At the common price this implies equal cost
increments. By \eqref{eq:recovery}, the sums of initial
cost increments are equal as well.

Transfer negative terms to the other side. Each side
has $2h_0$ options counting repetitions. By the priority
separation in \eqref{eq:fine}, the two sums of $r(i)$
agree. There are no carries between their digits.
Thus the two multisets of identifiers have equal power
sums through order $2h_0$. These determine the multiset.
Indeed for a multiset of size $m$ and power sums $p_j$
one recovers the elementary symmetric functions from
$e_0=1$ and $l e_l=\sum_{j=1}^l(-1)^{j-1}e_{l-j}p_j$,
and hence the monic polynomial with those roots.
A target identifier of a switch is never an origin
identifier in this list. It determines its label and
its switch uniquely. The subsets are therefore identical.
Consequently
\[
  (t/h_0)^{h_0}\le\binom{t}{h_0}
       \le\prod_{i=1}^d(2h_0 W_i+1)=O_{d,h_0}(V).
\]
This holds simultaneously on all paths, with no union
bound. If cost is linear, take the price giving a tie
between all options at every label.
\end{proof}

To implement Lemma~\ref{le:base}, express each two-sided
box constraint as an equality plus one bounded continuous
slack, itself a simplex with two options, zero and the
width. Only a fixed number of rows is added. Apply the
local product LP algorithm of Chen, Huang, Mao and
Zhang~\cite[Lemma A.3]{ch} with common polylogarithmic
denominators. This takes a scan up to logarithmic factors.
The original objective on regular switches has a supporting
price by duality. In particular, rounding to a positive
option preserves that price, irrespective of how a basic
solution was selected. In the definition of $D_0$ above
the power in $M$ is fixed by $d,\Delta$ before choosing
the exponents for the logarithmic tolerances.

\subsection{Summing the recursion tree}\label{sec:potential}
Let
\[
 \zeta=\zeta_m=\frac{b_1}{1000(d+2)^2},\qquad
 \zeta_c=\frac{b_1}{1000(D_1'+1)},\qquad
 \Phi=B^k\Vol^{1+\zeta}\rho^{\zeta_c}
                                   m_{\rm all}^{\zeta_m}.
\]
The term $m_{\rm all}$ is used solely in the analysis.
By the lower bounds on density and $\rho$,
\[
  1+\Vol+B^k\Vol\le
        C_k p^{D_1'\zeta_c}R^{k_*\zeta}\Phi .
\]
At fixed rank, summing over cosets in \eqref{eq:index}
absorbs their number. A pure fixing pass costs a factor
at most one. A size decrease contributes at most
$(C/Z)^{\zeta_m}$. There are at most $\ell^{G_1}$ colors,
where $G_1=O(G+1)$ by Lemma~\ref{le:reserve}. The ratios
of total child potential to parent potential from
horizontal and cost classes, respectively, are bounded by
constant multiples of
\begin{align*}
 \ell^{G_1+(a+2)k+D+1+(6k-D)(1+\zeta)+o(1)},\\
 \ell^{G_1+(a+2)k+D+1-J_c\zeta_c+o(1)} .
\end{align*}
In particular the coefficient on $D$ in the first
exponent is $-\zeta$. Choose $G$ large, then $D$ large
enough for the first exponent to be below $-3$ for all
$k\le k_*$ and $J_c$ large enough for the second.
Choose the cover accuracy, then $K_{\rm dep}$, then $A$,
then $C_\gamma$ for interpolation and $C_*$ for added axes.
These choices have no effect on the power exponents of $p$.
All fixed-rank main steps together contract by a factor
at most $1/2$ for large $p$.

For a rank drop, \eqref{eq:drop} absorbs the coset count
against the change of $B^k\Vol$, leaving at most
$C_k R^{(k-l)\zeta}$. For an addition the analogous
factor is at most $s^2\ell^{O(1)}$. There are at most
polylogarithmically many classes before splitting by
cosets, including grid points, so these extra factors
on the bounded number of rank changes are polylogarithmic.
More explicitly, sum fixed-rank generations by a geometric
series up to the first rank change, charge its children
with the preceding factors, and repeat. The total units
of loss and number of additions are each at most $k_*$.
Using $\Vol_{\rm root}\le2^d V$ and
$m_{\rm all}\le C_d p^{d(1+\alpha)}$ gives
\begin{equation}\label{eq:sum}
 \sum_{\rm nodes}\left(1+\Vol+B^k\Vol\right)
                    =\Ot_{d,\Delta}(V p^{\Delta/5}).
\end{equation}
Indeed, beyond $V$ the exponent is at most
\[
 d b_1+d\zeta+d(1+\alpha)\zeta_m+
 D_1'\zeta_c+(2+6\zeta)\alpha k_*+o(1)<\Delta/5 .
\]
The bound includes the steps before and after the
directional fixing. In particular it pays for lattice
thinning even when rank is unchanged.

At a dependent terminal the entries differ on at most
$T_0+O(B\ell^3)$ labels by Lemmas~\ref{le:loss}
and~\ref{le:ties}. Their original axes have that diameter,
and all other horizontal axes have diameter at most $B$
by \eqref{eq:diam}. Different merged weights have different
horizontal keys by recovery. Counting lattice points within
the coset gives $\Ot(B^k\Vol)$ entries, also valid at rank
zero. A dictionary terminal contributes at most one
prediction. Equation~\eqref{eq:sum} therefore bounds both
the number of predictions and the number of retained
entries after each pruning.

There is no circular assumption on the input list size
in the projected cover. The dictionary uses polylogarithmic
grids, so the proof first bounds its size independently of
any table. A leaf then starts with at most $O_d(V|\cD|)$
proposals. Once two children have passed the pruning
bound their union is tested on at most the product of their
two bounds. The projected cover therefore receives only
polynomial lists, by induction up the partition tree.

\section{Moving between predictions}\label{sec:edits}

A separate scan of all options for every prediction would
give a cubic dependence on $V$. We prove that a traversal
of the dictionary can change one label at a time with
nearly linear total length in $V$. Two assignments at an
edge need not use the same price, and their admissible
menus need not be equal.

\begin{lemma}[Movement on common options]\label{le:steinedit}
Let $a,a'$ be two integral choices on a common list of
labels. Suppose that on each differing label both choices
are available to both price comparisons and that $a,a'$
minimize a common cost label by label at two horizontal
prices. Suppose that at most $T_0$ labels have ties at the
first price. In rank $k$ let the increments belong to
$\Gamma$, have norm at most $R$, and have total of
infinity norm at most $D'\ge R$. Then
\[
      \dist_{\rm H}(a,a')\le
           T_0+C_k(D'+T_0 R)^k\Vol .
\]
\end{lemma}
\begin{proof}
Remove the tied labels. On every remaining change from
$a$ to $a'$ the reduced cost at the first price increases
strictly. At the second price it does not increase.
Thus no nonempty sublist of these changes has sum zero in
the horizontal coordinates. Such a sum would cancel both
price terms and imply a strictly positive and a nonpositive
cost increase for the same switches.

The remaining total $z$ has norm at most $D'+T_0 R$. Append
$-z$ and order by Steinitz's lemma so every partial sum
is in the cube of radius $k(D'+T_0 R)$. Record the lattice
point and whether the appended vector has occurred.
Equal records would give a nonempty zero sum of ordinary
changes. Counting lattice points with covering radius
at most $kR$ gives the claim, restoring the removed labels.
The rank-zero assertion is immediate.
\end{proof}

\begin{theorem}[Total edits]\label{th:edits}
The dictionary
can be traversed with
\[
          \Ot_{d,\Delta}(V p^{\Delta/4})
\]
single-label edits, including the return along every
edge. A traversal starts at one complete assignment.
\end{theorem}
\begin{proof}
Store the rounded reference of Lemma~\ref{le:base}
at each visited node. A directional fixing that leaves
the rank unchanged keeps the very same reference. Its
cost and all individual support losses remain small, as
proved in Lemma~\ref{le:guard}. Regard a rank-changing
fixing, an ordinary restriction, a size decrease and a
lift as separate edges, never combining a lift with
a later restriction.

\smallhead{A restriction}
Use the old coordinates to compare the parent reference
$a$ and the new reference $a'$. Their total horizontal
difference is at most $O(BR\ell^{10})$ by the parent
window and the additional old box in Lemma~\ref{le:base},
including rounding by at most $k_*R$.
We first bound the number of labels on which the old
reference is missing in the child. Explicit fixings
affect $O(B\ell)$ labels. For a new support record
consider any member of its class of dictionary grid
points. Its total loss divided by the tolerance is
$O(B)$, with the grid slack included. Both it and the
parent reference are within $O(B\ell^8)$ of the common
center. Hence the parent reference has loss at most
$B\ell^{O(1)}$ in units of this tolerance, since row
norms and inverse tolerances are polylogarithmic.
In particular at most $B\ell^{O(1)}/R$ labels lose
their reference to this score. Trimming an old record
cannot increase its previous score. More generally
Lemma~\ref{le:base} bounds the old normalized loss as
well. Thus $O(B\ell^{O(1)})$ missing labels suffice.
Deleting them from the comparison changes the total
bound to at most $BR\ell^{O(1)}$.

Every other pair of choices lies in both products.
The parent minimizes its cost at a price. The child
also minimizes that old cost at some old price on its
own product. Indeed at unchanged rank an invertible
horizontal change and a positive cost scaling plus a
horizontal form preserve precisely this property. On
a rank drop the new coordinates are a projection of
the old ones and the cost is unchanged. Pulling back
the new price suffices. Apply Lemma~\ref{le:steinedit}
in the parent coordinates, using $T_0=o(B)$ from
Lemma~\ref{le:ties}. Including the removed
labels, this edge costs at most
\begin{equation}\label{eq:edge}
      \ell^{O(1)}\left(B+(BR)^k\Vol\right)
\end{equation}
edits.

\smallhead{A lift}
Here the product stays the same. In the new coordinates
the old price ignores the added axis, with the same
minimizers. The new reference minimizes the same cost
at its own price. Their old horizontal totals differ by
$O(B\ell^8)$. For the new axis, the old reference need
not be in the particular grid cell giving the lift.
Nevertheless, its joint distance from the cell point
$v$ is $O(B\ell^8)$. Equation~\eqref{eq:slope} gives
$g(A_a)\le\kappa+O(\kappa\ell^8/\delta)$ and
$\xi|A_a^c-v_c|=O(\kappa\ell^8/\delta)$.
Consequently
\[
 |Z'(a)-\lambda X(a)-(\beta-\xi v_c)|
                \le g(A_a)+\xi|A_a^c-v_c|=\ell^{O(1)}.
\]
After division by $\omega$ this is at most $B$ for
large $p$. The child reference is in its own window.
Apply Lemma~\ref{le:steinedit} in the \emph{child}
coordinates. This bounds the edge by \eqref{eq:edge}
with the child rank and density. Using the parent lattice
for this step would miss the added integer equation.

\smallhead{Summation}
A dictionary node has polylogarithmically many children,
since it does not split into key cosets. Charge the first
kind of edge to its parent and the second to its child.
By \eqref{eq:sum}, $B\le 2p^{b_1}$ and $R^{k_*}\le
p^{3\alpha k_*}$, the sum is
$\Ot(Vp^{\Delta/5+b_1+3\alpha k_*})=
\Ot(Vp^{\Delta/4})$. Reversing the traversal doubles
the number of edits. To produce the edit list compare
the new choices on labels active at the parent. Its
other labels were already singletons and stay fixed.
Section~\ref{sec:time} pays separately for these comparisons.
\end{proof}

\begin{example}[Why both price comparisons are used]
Take three switches with changes $(1,0)$, $(0,1)$ and $(-1,-1)$ at three
different labels. They have total zero. If each old
choice is the unique minimizer at price $(2,3)$ for
the objective $C-(2,3)X$, the changes in cost are
strictly larger than $2,3,-5$, respectively. Their
sum is positive. If all three new choices were best
at any other common price, summing its inequalities
would make the cost sum nonpositive. This is the
contradiction used in Lemma~\ref{le:steinedit}. It
fails if an old choice is absent from the new menu.
The score estimate in the proof is what pays for
those missing choices.
\end{example}

\section{Implementation and total time}\label{sec:time}

\subsection{The cost of processing a regular product}
Let $n_A$ denote the number of regular options on labels
with at least two regular options at node $A$.
The density of that node is $\Vol_A$.
\begin{lemma}[Length of the active lists]\label{le:active}
At every node passing the missing-baseline test,
\[
                 n_A=O_d\bigl(V(1+R^k\Vol_A)\bigr),
\]
with a dimensional lattice-counting constant depending
also on $\Delta$.
\end{lemma}
\begin{proof}
First consider the labels whose original baseline is still
available. Every other option gives a nonzero original
displacement. Its current increment is in $\Gamma$ of norm
at most $R$. By recovery, distinct original displacements
give different increments. There are $O_k(R^k\Vol_A)$
possibilities. By Lemma~\ref{le:kernel} each is on at most
$K_1$ labels. On nonsingleton labels the number of baselines
is at most the number of these other options. There are
$O_d(V)$ labels without an available original baseline by
the test, since $B\ell^5=o(V)$. On each, count lattice
increments from any one remaining option, again obtaining
$O_k(R^k\Vol_A)$ options. This proves the estimate.
\end{proof}

Store only these active lists, offsets and references
to the fixed choices. Once a label is a singleton it has
zero difference from its own base, zero trimmed score,
and contributes nothing to later switch calculations.
The missing-baseline count includes such labels. Update
it at deletion, before dropping a singleton from the
lists. The total on fixed labels is carried by translation.
One may store a persistent tree of choices indexed by
label, changing a leaf and its path in $O(\log N)$ time.

Each main node has only polylogarithmically many different
products \emph{before} any resulting lattice coset split.
For each such product, compute the restricted lists, centers
and changes to fixed data once by a scan of the parent.
All cosets of this particular transition use those lists.
Partition entries by reducing their key differences modulo
the new lattice, testing the complementary rational
coordinates first for a proper subspace. At individual
children scan only the child active lists. The same
procedure applies to the directional fixing. A rejected
product pays only its parent's scan and the entry tests.
Thus a large lattice index never multiplies an old scan
by the number of its cosets. Equations~\eqref{eq:sum}
and Lemma~\ref{le:active} give a total scan length of
\[
               \Ot(V^2p^{\Delta/5+3\alpha k_*})
\]
per recursion.

\subsection{Computing the short relations}
For precision we describe an elementary quadratic
implementation. It avoids a sparse convolution oracle.
Index stars by original vector and label, deleting all of
a selected label's stars together in a reserve attempt.
Set $m_A=|sS|$ at the node. We have
\[
       m_A\le C_k (sR)^k\Vol_A,\qquad
       \sum_A m_A\le \Ot(Vp^{\Delta/5+4\alpha k_*}).
\]
Distinct original sums recover from current sums and lie
in the cube of radius $sR$ in current space. Thus we can
afford $\sum_A m_A^2\le(\sum_A m_A)^2$ rather than a
bound linear in $m_A$.

Here is a direct implementation of the relation computation
in \CM, Section 9.3.3, with this budget. Divide the oriented
nonzero stars, one per opposite pair, in half recursively.
A singleton has one formal coordinate. At a merge take the
direct sum of the two already computed spaces. Their
dimensions are bounded by the short-sum argument, also
for every subset. Write $u_b'$ for the resulting columns,
with the opposite sign on negatives. For each original
sum $t$ of a word of length $s$ including zero padding,
let $n_t$ count its words, $p_t$ sum their lifted totals
and $J_t$ sum the outer products of their lifted totals.
For appending a letter $b$ with column $u$ the increments
at index $t+b$ are
\[
 n_t,\qquad p_t+n_tu,\qquad
             J_t+p_tu^\top+up_t^\top+n_tuu^\top .
\]
Start at zero with the single empty word. Compute the kernel of
$\sum_t(n_tJ_t-p_tp_t^\top)$. The quadratic form is the
sum of the unnormalized variances of the projected word
values at each sum. Its kernel is exactly the rows giving
equal values to all representations of any sum. Splitting
a signed relation of length at most $2s$ into two sides
and padding by zeros shows that applying a basis of this
kernel imposes exactly the required additional relations.

For a subset with $u'$ letters up to sign, an iteration
examines $O((u'+1)m_A)$ pairs. The sum of $u'+1$ on a
level is $O(m_A)$. Thus the whole tree costs
$\Ot(s^{10}m_A^2)$ bit operations. To detail the precision,
after each merge use a tuple basis with coordinates bounded
by two, replacing any column with coordinate larger than
two in absolute value into the corresponding basis position.
Each replacement more than doubles the absolute determinant.
By the index estimate for this subset, all resulting coordinates
have a common $O(\ell)$-bit denominator. Before renormalization
the word counts have $O(s\ell)$ bits and the same order
suffices for the first two moments and fixed-dimensional
minors, using the common child denominators. Even allowing
$O(s\ell)$ replacements and quadratic arithmetic on these
numbers is covered by the displayed factor. This calculation
needs no estimate involving $s^r$ as an extra time multiplier.

During reserve construction recompute \eqref{eq:size} by
$s$ rounds of adding one available star to a short sum
and sorting. For a batch, its lifted subset sums belong
to the $O(s\ell)$-fold lifted sumset, of size
$\ell^{O(1)}m_A$ by the doubling estimate in
Section~\ref{sec:stars}. Test the translation gains by
scanning the sumset for every available vector. Lattice
and tuple tests are scans in fixed dimension. The number
of selections is $O(B\ell)$ including unsuccessful
attempts. A conservative total per node, including
relation computation, is
\begin{equation}\label{eq:worknode}
          \Ot\bigl((1+B)s^{10}(1+n_A+m_A^2)\bigr).
\end{equation}
All $s$-sum and lift calculations concern one family of
vectors. Even if an option occurs on many labels it
contributes a single generator for its displacement.
Its list of labels is used only to realize a particular
switch and to update availability.

\subsection{Geometric queries and precision}
A support query on $\mathcal P$ or $K$ independently
optimizes a linear form over each current menu. This takes
one scan by the star representation. Use the equivalence
of strong optimization and separation for well-described
rational polyhedra~\cite{gls} in fixed dimension. The
number of oracle queries is polynomial in the bit bounds
below. In particular test containment of the depth cube
at its vertices. For supporting slopes at a slice optimum,
a proposed affine bound is separated by optimizing its
violation over $\mathcal P$. The directional fixing uses
the same construction on an epigraph in row space. Dual
linear programming for the reference uses the product
minimum of a cost plus a horizontal form and an explicit
box. The number of nested reductions is constant.

Current vectors in one coordinate system use common
denominators. Initially all data have $O(\ell)$ bits.
A vertex of a sum of menu polytopes is the sum of one
vertex per label. This adds only $O(\ell)$ bits beyond
the common bit bound. Facet and affine hull descriptions
in fixed dimension then have polynomial bit lengths
by determinants. Use exact temporary rows in the geometric
oracles. For stored supporting rows and tolerances use
the rounding rule of \CM, Section 9.3.1, with grid
$2^{-\ell^2}$ and a fixed slack factor. For example, when
one cost component is $-1$ retain it exactly, round the
other and eliminate the cost component with that rounded
multiplier. In general normalize the larger nonzero cost
component for cancellation or use the bounded multipliers
of the cover and round its two scaled rows with the same
common last component. Horizontal-only rows require no
cancellation. Norms of normalized rows and inverse widths
are polylogarithmic. On the polynomially bounded regular
sums the rounding error is smaller than every inverse
power of $\ell$. Horizontal key differences have polynomial
size by \eqref{eq:diam} and the original row bounds.
Round only the stored horizontal forms after cancelling
the cost component exactly. No bound on the scalar key
diameter is required. An $o(1)$ perturbation of a
width-normalized row on the cube changes the volume
comparison by at most a $1+o(1)$ dilation in either
direction. Recompute the maximum determinant basis with
the stored data and use the same records for trimming.
The constant slack absorbs these errors.

Each ordinary linear update adds polylogarithmically
many bits to the common denominator and numerators.
At a projection or a lift, computing a minor inverse,
the slope and the new integer coordinate increases the
bound by at most a fixed polynomial in its previous
value and $\ell$. There are a bounded number of such
changes. A record is always evaluated in its own system.
The sum of $O(\ell)$ terms with different common
denominators in the reference objective still has
polylogarithmic bit length. The dual solution for that
objective is used to select options and is never made
a new coordinate. Lattice bases and cosets are computed
by fixed-dimensional integer elimination after clearing
denominators, maintaining a reduced integer basis. These
observations justify polylogarithmic bit cost per operation
apart from the temporary word moments already charged
in \eqref{eq:worknode}.

\subsection{Pricing all predictions and evaluating all proposals}
For a leaf maintain a minimum structure for each original
displacement $v$. At a label $j$ of the leaf currently
predicted as $a$, insert for each option $z\ne a$ the
record
\[
      \bigl(w_j(z)-w_j(a),\ c^0_j(z)-c^0_j(a),\ j,z\bigr).
\]
Keys use displacement first and cost second. Initialize
with one complete prediction or the root reference in
$O_d(V^2)$ operations up to logarithms. Traverse the
dictionary reference tree. A change at one label deletes
and reinserts at most $O_d(V)$ records, including the
changes needed to undo moves. At each accepted prediction
read all $O_d(V)$ minima and the predicted total for the
leaf. By Theorem~\ref{th:edits}, the total cost per
leaf is $\Ot(V^2p^{\Delta/4})$.
For equal cost increments compare the two resulting
assignments on the labels of the two proposed switches,
examining the earlier label first. They agree everywhere
else. The order between two unaffected records remains
unchanged when a third label is edited. Remove the records
of an edited label before changing its reference. These
comparisons cost polylogarithmic time.

\smallhead{Representing assignments and checking a merge}
Use a persistent binary tree indexed by the labels, with
a common blank outside a specified sample. Assign the
same identifier to equal nodes by storing the level
and the ordered child identifiers in a deterministic
search tree. A root then represents an
assignment exactly and its comparison with another root
finds the first different label in logarithmic time.
One updated label costs polylogarithmic time. For a fixed
sample, initialize one prediction by scanning $N$ labels.
Build the roots for all predictions restricted to that
sample by a single traversal of the edit list, ignoring
updates outside the sample. This costs
$\Ot(N+E+|\cD|)$ per sample. This scan over $N$ is once
per node of a \emph{partition tree}, never once per
geometric pruning node.

For an internal merge with left prediction $D$, the
left edit list is already known. Compare the right state
root with the precomputed root of $D$ on the right sample.
Descend on unequal subtrees only, stopping after $H_2+1$
different leaves. This costs $\Ot(1+H_2)$ and, if the
pair passes, supplies the missing right edits. On the
union use the already computed prediction root and apply
the combined edit list. The total weight and cost add
directly. Thus all tie comparisons, including on the union
of interleaved sets of labels, take polylogarithmic time.
A representation inherited from either of two identical
assignments still has the originating-leaf property.

The pruning step also needs rapid evaluations. For any
of its nodes and any current additive statistic on regular
choices, use the function on \emph{original} options
\[
       \varphi_j(z)=
       \begin{cases}
           v_j(z)-v_j(a_j),&z\in Y_j,\\
           0,&z\notin Y_j .
       \end{cases}
\]
It vanishes at every singleton. Obtain all prediction sums
on the sample by an initial scan of active menus and one
traversal of the dictionary edit list. The initial values
of the prediction on that scan can be read from its
persistent tree at the active indices only. Each edit changes
only one summand. A proposal sum is now the corresponding
prediction sum corrected at its at most $H_2$ edits.
This is exactly the surrogate sum, even for an edited
option that has become exceptional. The same procedure
computes $Z'(\bar x_i)$ when needed. For the sample
reference itself read the choices of its prediction,
with its edits, on active labels only. Common offsets
are translations. Thus no per-proposal scan of all
labels and no listing of all exceptional sets is needed.
The traversal costs $\Ot(Vp^{\Delta/4})$ per node beyond
scans. A node has only polylogarithmically many distinct
shared statistics, including all colors before a coset
split.

\smallhead{Disclosure of AI assistance}
ChatGPT assisted in developing arguments, drafting the text,
checking examples and reviewing proofs. These checks do not
constitute independent verification by the authors.

\clearpage
\phantomsection

\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}
\small
\bibitem{ch} L. Chen, Z. Huang, Y. Mao and G. Zhang.
\emph{Faster Algorithms for Multi-Choice Integer Programming}.
\href{https://hexagonmath.org/pdf/2612.06040v2}{Hexagon 2612.06040v2},
24 December 2026.
\bibitem{cm} L. Chen, Y. Mao and G. Zhang.
\emph{Faster Exact Algorithms for Makespan Minimization on Unrelated Machines}.
\href{https://hexagonmath.org/pdf/2612.12128v1}{Hexagon 2612.12128v1}, 30 December 2026.
\bibitem{gjs} K. Grage, K. Jansen and B. Schumacher.
\href{https://doi.org/10.4230/LIPIcs.WADS.2025.30}{Convolution and
Knapsack in Higher Dimensions}. \emph{WADS}, 2025.
\bibitem{steinitz} V. S. Grinberg and S. V. Sevast'yanov.
\href{https://doi.org/10.1007/BF01086559}{Value of the Steinitz constant}.
\emph{Functional Analysis and Its Applications} 14, 125--126, 1980.
\bibitem{gls} M. Gr\"otschel, L. Lov\'asz and A. Schrijver.
\emph{Geometric Algorithms and Combinatorial Optimization}.
Second edition, Springer, 1993.
\bibitem{paw} J. Pawlewicz.
\href{https://doi.org/10.4230/LIPIcs.ESA.2026.29}{Multiple-Choice
Knapsack with Small Items}. \emph{ESA}, 2026.
\bibitem{lll} A. K. Lenstra, H. W. Lenstra Jr. and L. Lov\'asz.
Factoring polynomials with rational coefficients.
\emph{Mathematische Annalen} 261, 515--534, 1982.
\end{thebibliography}
\end{document}